\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=137mm,textheight=207mm,centering,headheight=18pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{23,43,65}
\definecolor{pine}{RGB}{5,97,85}
\definecolor{clay}{RGB}{155,66,29}
\hypersetup{pdftitle={The exact amplification frontier for unambiguous Arthur–Merlin communication on partial functions},pdfauthor={David Ganz},pdfsubject={Communication complexity},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=pine,urlcolor=pine}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}

\newcommand{\U}{\mathcal U}
\newcommand{\pub}{\mathrm{pub}}
\newcommand{\priv}{\mathrm{priv}}
\newcommand{\dt}{\mathrm{dt}}

\newcommand{\WAPP}{\mathsf{WAPP}}
\newcommand{\UWAPP}{\mathsf{UWAPP}}

\newcommand{\A}{\mathcal A}

\newcommand{\kk}{{\boldsymbol{k}}}
\newcommand{\jj}{{\boldsymbol{j}}}
\newcommand{\aVec}{{\boldsymbol{a}}}
\newcommand{\hh}{{\boldsymbol{h}}}
\newcommand{\ttt}{{\boldsymbol{t}}}
\newcommand{\xx}{{\boldsymbol{x}}}

\newcommand{\IP}{\mathrm{IP}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\abs}[1]{\left|#1\right|}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}The exact amplification frontier for\\[3pt]
unambiguous Arthur--Merlin\\[3pt]
communication on partial functions\par}
\vspace{3mm}
{\large David Ganz\par}
\end{center}

\begin{abstract}
In an unambiguous Arthur--Merlin protocol each yes input has at most one accepting proof for each choice of coins. We determine exactly which completeness and soundness parameters imply which others at polylogarithmic cost for two-party partial Boolean functions. For completeness $c$ and soundness error $s$ with $0<s<c<1$, the largest guaranteed completeness at a given positive soundness error is the polygonal interpolation of the points $(s^j,c^j)$ for nonnegative integers $j$. This holds separately for public and private coins. In particular, every two distinct constant symmetric errors below one half give distinct classes.

We prove a simultaneous version for any finite list of available parameter pairs. Mixtures of at most two products of independent tests suffice. One family for each list witnesses every failed implication with logarithmic private cost at the source and linear public cost at the target.

Our proof applies the rectangle approximation theorem of G\"o\"os, Lovett, Meka, Watson and Zuckerman to the numbers of accepting proofs and of pairs of such proofs. On sparse block promises, vanishing of the second count at one level controls all other levels. A deletion estimate gives the sharp first-order loss near perfect completeness.
\end{abstract}
\vspace{4mm}
\noindent\textbf{Key words.} Communication complexity, unambiguous proofs, amplification, conical juntas, query complexity.
\par\smallskip
\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 68Q11. Secondary 68Q10, 68Q15, 68Q17.
\clearpage
\tableofcontents

\section{The amplification question}\label{sec:intro}

An Arthur--Merlin communication protocol draws coins and then asks for a certificate. For each outcome of the coins, the inputs accepting a particular certificate form a rectangle. The protocol accepts when at least one certificate works. In the unambiguous model of G\"o\"os, Pitassi and Watson \cite{GPW} a yes input can admit at most one such certificate at a time. This condition is imposed for each outcome of the coins. A no input can have many accepting certificates on an unlucky outcome.

The promise of uniqueness changes what repetition can do. Suppose one run accepts yes inputs with probability at least $c$ and no inputs with probability at most $s<c$. Requiring two independent runs to accept reduces the latter bound to $s^2$. There is at most one accepting pair of proofs on every yes input. The price is that the guaranteed acceptance on yes inputs drops to $c^2$. If we ask instead that at least one run accept, two successful runs may allow two different proofs specifying which run to use. Ordering the runs does not solve the problem. A proof using the second run would also have to certify failure of the first.

G\"o\"os, Pitassi and Watson \cite[Remark~1 and Section~9]{GPW} ask about increasing completeness while preserving unambiguity. Gavinsky \cite[Definitions~2.10--2.11 and the discussion following them]{Gav} distinguishes perfect completeness from bounded error and points out the difficulty with majority. We give the full comparison of constant parameters on partial functions. A conversion here may replace the entire protocol. It may use the full description of the problem and need not treat the given protocol as a subroutine.

\subsection{The single-source theorem}

Use $\U^{\pub}_{c,s}$ and $\U^{\priv}_{c,s}$ for the classes of families of partial Boolean functions on pairs of $N$-bit strings having polylogarithmic-cost public- and private-coin protocols, respectively. The first index is the required lower bound on acceptance on yes inputs. The second is the upper bound on acceptance on no inputs. We fix
\[
                 0\le s<c\le 1,\qquad 0\le v<u\le 1.
\]
Section~\ref{sec:model} gives the full conventions. In particular, coin spaces are finite and may carry arbitrary probability weights.

For $0<s<c<1$ define $B_{c,s}(0)=0$. For $0<v\le 1$ choose any integer $j\ge0$ such that $s^{j+1}\le v\le s^j$, put
\begin{equation}\label{eq:theta}
       \theta=\frac{v-s^{j+1}}{s^j-s^{j+1}},
       \qquad B_{c,s}(v)=\theta c^j+(1-\theta)c^{j+1}.
\end{equation}
At a shared endpoint either choice gives the same answer. On the remaining edges define
\begin{align}
 B_{c,0}(v)&=c+(1-c)v,\qquad 0<c\le1,\label{eq:zero}\\
 B_{1,s}(v)&=\ind_{\{v>0\}},\qquad 0<s<1.\label{eq:perfect}
\end{align}
The jump in \eqref{eq:perfect} matters when the target requires zero soundness error.

\begin{theorem}[Exact tradeoff]\label{thm:one}
For public coins,
\[
       \U^{\pub}_{c,s}\subseteq\U^{\pub}_{u,v}
               \quad\Longleftrightarrow\quad u\le B_{c,s}(v).
\]
For private coins,
\[
       \U^{\priv}_{c,s}\subseteq\U^{\priv}_{u,v}
               \quad\Longleftrightarrow\quad u\le B_{c,s}(v).
\]
Whenever the inequality holds, a protocol of cost $C$ can be converted within its coin model at cost $O_{c,s,u,v}(C+1)$. For each fixed $(c,s)$ a single family has private cost $O(\log(N+1))$ at these source parameters and public cost $\Omega_{c,s,u,v}(N)$ for every fixed target violating the inequality.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=8cm,y=5cm,font=\small]
\fill[pine!9] (0,0) -- (0.00390625,0.31640625) -- (0.015625,0.421875) -- (0.0625,0.5625) -- (0.25,0.75) -- (1,1) -- (1,0) -- cycle;
\draw[-{Latex}] (0,0)--(1.09,0) node[right]{$v$};
\draw[-{Latex}] (0,0)--(0,1.12) node[above]{$u$};
\draw[ink!50,dashed] (0,0)--(1,1);
\draw[thick,pine] (0.00390625,0.31640625) -- (0.015625,0.421875) -- (0.0625,0.5625) -- (0.25,0.75) -- (1,1);
\draw[thick,pine,dotted] (0,0)-- (0.00390625,0.31640625);
\foreach \x/\y in {1/1,.25/.75,.0625/.5625,.015625/.421875,.00390625/.31640625}
 \fill[pine] (\x,\y) circle (1.9pt);
\node[above right] at (1,1) {$j=0$};
\node[fill=white,inner sep=1.5pt] at (.25,.879) {$j=1$};
\node[right] at (.077,.535) {$j=2$};
\node[right] at (.015625,.421875) {$j=3$};
\node[below left] at (0,0) {$0$};
\draw[densely dotted,clay!65] (.5,0) node[below] {$1/2$}--(.5,.833333)--(0,.833333) node[left] {$5/6$};
\fill[clay] (.5,.833333) circle (2.2pt);
\end{tikzpicture}
\caption{Completeness against soundness error for $(c,s)=(3/4,1/4)$. Each solid segment is optimal. The omitted tail continues through all higher powers down to the origin. Above the diagonal, shading indicates attainable guarantees.}
\label{fig:curve}
\end{figure}

\begin{example}
At $(c,s)=(3/4,1/4)$, allowing soundness error $1/2$ lets us raise completeness to $5/6$. The optimum uses the original protocol with probability $2/3$ and accepts unconditionally with probability $1/3$. Conversely, insisting on completeness $9/10$ requires soundness error at least $7/10$ in general. These claims include protocols of arbitrarily high polylogarithmic cost. Figure~\ref{fig:curve} illustrates the interpolation.
\end{example}

\begin{corollary}[Symmetric errors]\label{cor:symmetric}
In either coin model, with its superscript omitted,
\[
  \U_{1,1/2}\subsetneq \U_{1-\epsilon,\epsilon}
             \subsetneq\U_{1-\delta,\delta}
                 \qquad (0<\epsilon<\delta<1/2).
\]
Also $\U_{1,0}\subsetneq\U_{1,1/2}$.
\end{corollary}

\begin{proof}
Perfect completeness allows independent conjunctions to reduce any soundness error below one to any positive constant. Relaxing both parameters gives the second inclusion. In the reverse direction $B_{1-\epsilon,\epsilon}(1/2)<1$, and $B_{1-\delta,\delta}(\epsilon)\le 1-\delta<1-\epsilon$. Finally $B_{1,1/2}(0)=0$.
\end{proof}

\subsection{Why the lower bound is a question about counts}

For a fixed input let $K$ be the number of accepting proofs on a random seed. The protocol constraints involve $\Pr[K>0]$. Positive linear methods for rectangles apply directly to $\E K$. The two quantities agree on yes inputs. They can differ exponentially on no inputs, even when the protocol has a small constant error.

Consider also the positive quantity $\E\binom K2$. It vanishes on yes inputs. On our examples the vanishing of this quantity at one well-chosen yes level forces it to be small at the no level. This controls the excess of $\E K$ over $\Pr[K>0]$ there. The force of the argument is that the same level also normalizes $\E K$. We can therefore use the two counts to derive a convex constraint on the acceptance probabilities without assuming any upper bound on the number of simultaneous proofs on a no input beyond the protocol cost.

The examples have $t$ blocks. Each block is empty or contains a unique marked position. A protocol can choose a block at random and ask for the marked position. On inputs with $j$ nonempty blocks it accepts with probability $j/t$. Asking for marks in $k$ distinct random blocks gives the profile
\begin{equation}\label{eq:preview}
             R_{t,k}(j)=\frac{\binom jk}{\binom tk}.
\end{equation}
We show that all sufficiently cheap protocols have approximately this form after taking a subprobability mixture over $k$ and averaging over positions. Each mark is encoded using an inner product shared between the players. The communication argument uses Theorem~1 of G\"o\"os, Lovett, Meka, Watson and Zuckerman \cite{GLMWZ}. The input to this theorem is a rectangle or an intersection of two rectangles. The input is never the full union of the accepting rectangles.

Taking $j/t\to x$ and keeping $k$ fixed turns \eqref{eq:preview} into $x^k$. In the single-source problem the three densities of interest are $s,c,1$. Their powers give exactly the points used in \eqref{eq:theta}. Large $k$ require separate control, particularly when $c$ approaches one.

\subsection{Further results and proof organization}

The comparison extends to several protocols for the same problem, with a different source guarantee for each. Section~\ref{sec:geometry} states the general theorem and proves its optimality in the direction of constructing protocols. Sections~\ref{sec:blocks}--\ref{sec:comparison} establish its converse away from zero target soundness. Section~\ref{sec:exact} treats exact soundness. Section~\ref{sec:family} combines the examples into one family and completes Theorem~\ref{thm:one}. The proof yields a logarithmic versus linear gap at each failed conversion.

The same method yields information beyond the inclusion order. Sections~\ref{sec:profiles} and \ref{sec:stability} study the possible averaged acceptance profiles and describe what near equality forces in their positive representations. Sections~\ref{sec:deletion} and \ref{sec:slope} compute the optimal leading loss of completeness when a vanishing fraction of blocks is missing. Section~\ref{sec:wapp} applies this calculation to small-error approximate counting in communication. Section~\ref{sec:query} gives an independent query analogue. Section~\ref{sec:coins} discusses public simulations by private coins and the role of exact parameters.

\section{Protocols and related work}\label{sec:model}

\subsection{The two experiments}

A partial Boolean function is a map $f:D\to\{0,1\}$ with $D\subseteq X\times Y$. All sets here are finite. Write $D_1=f^{-1}(1)$ and $D_0=f^{-1}(0)$. A rectangle is a set $A\times B$ with $A\subseteq X$ and $B\subseteq Y$. Rectangles need not be contained in $D$. We allow repeated rectangles with distinct labels, which count separately as proofs.

\begin{definition}[Public coins]\label{def:pub}
A protocol of cost at most $C$, with $C$ a nonnegative integer, is a probability distribution on lists of at most $2^C$ rectangles. For a list $r$ let $K_r(x,y)$ count the rectangles containing $(x,y)$. For every list of positive probability and every $(x,y)\in D_1$ require
\[
                         K_r(x,y)\le1.
\]
Acceptance means $K_r(x,y)>0$. The parameters $(c,s)$ mean that the probability of acceptance is at least $c$ on $D_1$ and at most $s$ on $D_0$.
\end{definition}

\begin{definition}[Private coins]\label{def:priv}
Alice and Bob draw independent $r_A,r_B$ in finite spaces $S_A,S_B$. Use a single list of at most $2^C$ rectangles in
\[
                (X\times S_A)\times(Y\times S_B).
\]
A label is accepted if $(x,r_A)$ and $(y,r_B)$ pass the respective local tests. Impose the same inequalities as in Definition~\ref{def:pub}, with uniqueness on every yes input for every pair of coins in the support.
\end{definition}

The label is a proof that can depend on both inputs and both coin outcomes. No communication is charged for drawing coins. The cost limits the number of possible labels. These definitions agree with the rectangle conventions in \cite[Section~2]{GPW}, up to the explicit choice of probability weights. We do not bound the time needed for a local test. Fixing both private coins gives an ordinary list of rectangles. It follows that a public-coin protocol can reproduce a private-coin protocol exactly at the same cost.

The order of randomness and the proof is also important. In the Merlin--Arthur model, studied for instance by Ghosh and Shah \cite{GShah}, the proof is fixed before the random verification. Here it can depend on the coins. If additional deterministic communication occurs after a label is given, the label can be augmented with the transcript. For fixed coins and fixed original label, the inputs taking a specified transcript form a rectangle, by imposing the successive consistency tests locally. A deterministic communication tree has at most one such transcript on any input. Concatenating labels and transcripts therefore preserves uniqueness and adds at most the depth of the tree to the cost. In particular, every deterministic protocol has a UAM implementation by naming an accepting transcript. We use only the rectangle definitions in lower bounds.

For a family $f=(f_N)_{N\ge1}$ take $X=Y=\{0,1\}^N$. Membership in the class means that some constants $b,d$ independent of $N$ give protocols of cost at most $b(1+\log N)^d$. All logarithms are binary unless indicated otherwise. The protocols may be nonuniform in $N$. Inserting finitely many lengths with exact deterministic protocols has no effect on membership. Throughout, an $\Omega(N)$ lower bound is required at every sufficiently large length.

\subsection{Distributions and finite coins}\label{sec:minimax}

The following elementary observation gives an exact reading of the symmetric-error separation in the distributional model. We include the quantifiers because replacing a hard condition on uniqueness by a small average probability of ambiguity would change the argument.

\begin{proposition}\label{prop:minimax}
Fix a cost $C$. A public protocol with symmetric error $\epsilon$ exists if and only if for every distribution $\mu$ on $D$ there is a single list of cost at most $C$ with $\mu$-error at most $\epsilon$, unambiguous on all of $D_1$. For perfect completeness the corresponding condition is that every distribution on $D_0$ admit a list of soundness error at most $s$ under that distribution, accepting all of $D_1$ exactly once.
\end{proposition}

\begin{proof}
The pure strategies for the list player are all lists meeting the global uniqueness constraint. There are finitely many. The other player chooses a promised input. The payoff to the input player is the indicator of a wrong answer. Finite minimax \cite{vN} equates the best worst-case expected payoff for a random list with the largest, over distributions on inputs, of the least expected error of a list. In the perfect-completeness case restrict the list player to lists covering every yes input once and the input player to $D_0$. This restriction is necessary since a public protocol of perfect completeness has no individual positive-weight seed that misses a yes input. If $D_0$ is empty the unconditional proof suffices.
\end{proof}

For asymmetric parameters one can instead give the input player payoff $c-\ind_{\{K>0\}}$ on $D_1$ and $\ind_{\{K>0\}}-s$ on $D_0$, and compare the value to zero. A deterministic list picked for an input distribution is required to be globally unambiguous even at yes inputs outside the support. This agrees with layer complexity one in \cite{Gav}. In the symmetric game, taking the union over fixed $\epsilon<1/2$ strictly enlarges each fixed symmetric class below $1/2$ by Corollary~\ref{cor:symmetric}.

A probability distribution on a finite set with rational weights is exactly a uniform distribution on a finite space with some outcomes repeated. In particular, a rational branch probability in the constructions below is allowed even if its denominator is not a power of two. For public protocols at fixed $N,C$ and rational parameters, allowing real weights does not change feasibility. The constraints define a rational polytope in the list probabilities. Any such nonempty polytope contains a rational point. For private protocols the constraints can be bilinear in the two sets of probabilities, and we use no rationality inference of this sort.

Both implications of Theorem~\ref{thm:one} also hold for protocols defined using uniform finite coin spaces when the four parameters are rational. The positive direction only adds rational mixtures, and the negative direction uses uniform finite coins on the easy side. The strict separations in Corollary~\ref{cor:symmetric} also hold at arbitrary real parameters with uniform finite coins. For this last assertion the positive directions use monotonicity and integer repetition, and the separating families have uniform finite coins. We do not impose a separate rule requiring each space to have power-of-two size.

\subsection{Context for the proof}

Communication complexity as introduced by Yao \cite{Yao} and the classes studied by Babai, Frankl and Simon \cite{BFS} supply the underlying rectangle language. We follow the conventions of the communication literature \cite{KN,Landscape}. Arthur--Merlin games in computational complexity have different resources \cite{BM,GS}. For instance, the distinction between public and private coins here concerns which of the two local tests sees a particular random value. Questions about reducing errors in interactive proof systems need not have the same answers.

The multiplicity of nondeterministic certificates already plays a role in work of Karchmer, Newman, Saks and Wigderson \cite{KNSW}. A bounded number of certificates per input is a pointwise structural restriction on a cover. In UAM, multiplicity can be bounded on one side only. G\"o\"os, Pitassi and Watson \cite[Theorem~18]{GPW} also study a relaxation allowing bounded overlap on yes inputs. An important feature of the present proofs is that the second factorial moment is exactly zero at one level. One cannot simply use a larger constant bound on that moment in its place.

Klauck's work on rectangle sizes, covers and Arthur--Merlin communication \cite{Kla03,Kla11} and the partition bound of Jain and Klauck \cite{JK} concern several ways of comparing probabilities or weights assigned to rectangles. The distinction between a weighted cover and the measure of its union is central here. The distributional method for disjointness in \cite{Raz} and the direct product setting in \cite{Kla10} provide related examples of using specially chosen input layers. Our layers count occupied blocks. A typical lower bound in this paper compares three or more distributions without requiring that all the support points of the full communication matrix be promised.

For composed functions there are a number of different ways to transfer bounds from a simpler space. The pattern matrix method \cite{Sher} uses polynomial approximation, and randomized lifting theorems such as \cite{Lift,CFKMP} relate query algorithms to communication protocols for appropriate gadgets. The result we need has a specific combination of positivity and precision. The junta theorem \cite[Theorem~1]{GLMWZ} approximates the density of each rectangle within each fiber by a nonnegative linear combination of conjunctions. The two error terms depend differently on the permitted width. We retain both terms until after summing with the coefficients appropriate to each factorial moment.

The comparison with approximate counting is particularly relevant. G\"o\"os et al.\ \cite[Theorem~6]{GLMWZ} distinguish constant errors for WAPP communication on partial functions. A WAPP protocol has a common scale for the acceptance probabilities. A UAM protocol does not come equipped with such a scale for its proof counts on no inputs. Section~\ref{sec:transfer} derives the needed control from unambiguity on yes inputs. It is this step that allows the same structural approximation to answer an amplification question in a different model.

\section{Products and mixtures of protocols}\label{sec:geometry}

Suppose a family has several protocols available, and it is permissible to use all of them. The geometry of this version explains why the single-source answer uses successive powers. Let
\[
  \A=((c_1,s_1),\ldots,(c_\ell,s_\ell)),\qquad
       0\le s_i<c_i\le1,\qquad 1\le i\le\ell
\]
be fixed and nonempty. For $\kk\in\N_0^\ell$ define
\[
     S_{\kk}=\prod_i s_i^{k_i},\qquad C_{\kk}=\prod_i c_i^{k_i},
            \qquad |\kk|=\sum_i k_i .
\]
Here $\N_0$ includes zero and $0^0=1$. For $0\le v\le1$ put
\begin{equation}\label{eq:hull}
 H_{\A}(v)=
 \sup\left\{\sum_{\kk}\lambda_{\kk}C_{\kk}\ :\
 \begin{array}{l}
 \lambda_{\kk}\ge0,\quad \sum_{\kk}\lambda_{\kk}\le1,\\
 \sum_{\kk}\lambda_{\kk} S_{\kk}\le v,\\
 \text{finite support}
 \end{array}\right\}.
\end{equation}
Unused weight corresponds to rejection. In particular $H_{\A}(1)=1$ by the empty product. At zero we require feasibility at zero, even if the limit from positive $v$ is larger. Define
\[
          c_*=\max\bigl(\{0\}\cup\{c_i:s_i=0\}\bigr).
\]

\begin{theorem}[Several sources]\label{thm:several}
In each of the public and private models $\sigma$,
\begin{equation}\label{eq:several}
     \bigcap_{i=1}^{\ell}\U^\sigma_{c_i,s_i}
       \ \subseteq\ \U^\sigma_{u,v}
           \quad\Longleftrightarrow\quad u\le H_\A(v).
\end{equation}
In the positive case one can mix at most two products, at cost $O_{\A,u,v}(1+\max_i C_i)$ for source costs $C_i$. In the negative case a family depending only on $\A$ has $O_\A(\log(N+1))$ private cost at every source and $\Omega_{\A,u,v}(N)$ public cost at every fixed failed target. These conclusions also hold with uniform finite coin spaces and rational parameters.
\end{theorem}

The direction from the numerical inequality to protocols uses no property of partial functions. All separations will use partial functions.

\subsection{Attainment and supporting lines}

\begin{lemma}\label{lem:hull}
We have $H_{\A}(0)=c_*$. If some $c_i=1$, then $H_{\A}(v)=1$ for every $v>0$. In all cases an optimum in \eqref{eq:hull} is attained by mixing at most two points from
\[
                \{(0,0)\}\cup\{(S_{\kk},C_{\kk}):\kk\in\N_0^\ell\}.
\]
If $\max_i c_i<1$ and $0<v<1$, there exist $A,B\ge0$ with
\begin{equation}\label{eq:support}
   C_{\kk}\le A S_{\kk}+B\quad\text{for every }\kk,\qquad
                  Av+B=H_\A(v).
\end{equation}
\end{lemma}

\begin{proof}
A product has $S_{\kk}=0$ if and only if it uses a factor with zero soundness error. Among those products $C_{\kk}$ is at most $c_*$. A single maximizing factor suffices when $c_*>0$. Otherwise one may reject. If $c_i=1$ and $v>0$, take enough copies of test $i$ to get soundness error at most $v$.

Suppose now $b=\max_i c_i<1$. Then $0\le S_{\kk}\le C_{\kk}\le b^{|\kk|}$. The displayed set with the origin included is compact. Its convex hull in the plane is compact as well. Indeed, an affine dependence lets us eliminate one point in any convex combination with more than three terms by changing the weights until one becomes zero. The set of combinations of at most three points is a continuous image of a compact space. At a fixed first coordinate, the top of the hull can be written using at most two points. A point strictly inside a nondegenerate triangle cannot be the top, and any degenerate triangle reduces to a segment.

For $0<v<1$ the maximum from \eqref{eq:hull} is also attained at first coordinate exactly $v$. If an optimum had first coordinate below $v$, mixing slightly with $(1,1)$ would improve it, since $(1,1)$ is the only point in the hull at height one. This proves the two-point assertion. The function $H_\A$ is nondecreasing and concave by mixing feasible combinations. At interior $v$, any slope between its right and left derivatives gives a supporting line from above. Both one-sided derivatives are finite and nonnegative, as follows by comparing adjacent chord slopes on a compact interval around $v$. The line has intercept at least $H_\A(0)\ge0$. This proves \eqref{eq:support}.
\end{proof}

\begin{proposition}\label{prop:easy}
The inequality $u\le H_\A(v)$ implies the inclusion in \eqref{eq:several} with the claimed cost and coin conventions.
\end{proposition}

\begin{proof}
For $\kk$ take $k_i$ independent copies of source $i$, all coins mutually independent. Require a tuple of proofs passing every check, with positions in a fixed order. The empty tuple always passes. The probability of existence of the tuple is the product of the individual acceptance probabilities, since the existence events are independent. For any fixed seed, uniqueness of individual successful proofs on yes inputs gives uniqueness of the tuple. The cost is at most $\sum_i k_i C_i$.

Use the mixture from Lemma~\ref{lem:hull}. In the private model Alice draws the branch as part of her private coins and checks a branch tag on the proof. Bob checks according to the tag. They can draw all the coins they would need on either branch in advance, independently. Only one tag can pass Alice's check. An origin branch rejects without accepting any label. This uses at most one extra bit above the larger tuple cost, even when lengths differ, by taking the disjoint union of the label sets. In the public model both parties can simply see the branch. At rational source parameters and rational $v$ an optimal mixture weight can be chosen rational by interpolation at rational first coordinates, using a single point when the first coordinates agree.
\end{proof}

\subsection{Recovering the single-source formula}

When $\ell=1$ and $0<s<c<1$, write $\alpha=\log c/\log s\in(0,1)$. The points in \eqref{eq:hull} lie on $y=x^\alpha$. A line through $(s^{j+1},c^{j+1})$ and $(s^j,c^j)$ has coefficients
\begin{equation}\label{eq:line}
       A=\frac{c^j(1-c)}{s^j(1-s)},\qquad
       B=c^j\frac{c-s}{1-s}.
\end{equation}
Both are positive. The graph of $x^\alpha$ is strictly concave, so it lies strictly below the extension of the chord outside the closed interval between its endpoints. Indeed, on either exterior side the chord slope to the nearer endpoint is strictly ordered with respect to the displayed slope. There are no further powers of $s$ inside the interval. Consequently all products obey $c^k\le A s^k+B$, with equality exactly for $k=j,j+1$. Interpolation proves $H_{\A}(v)=B_{c,s}(v)$ on this interval. A zero budget gives zero height. If $s=0$, the only relevant points are $(0,c)$ and $(1,1)$, giving \eqref{eq:zero}. Lemma~\ref{lem:hull} accounts for \eqref{eq:perfect}.

\begin{example}[A gain from two sources]\label{ex:two}
Suppose $(c_1,s_1)=(4/5,1/2)$ and $(c_2,s_2)=(7/10,1/3)$. At $v=1/6$, one copy of each gives completeness $14/25$. The first source alone has frontier
\[
      \tfrac13(4/5)^2+\tfrac23(4/5)^3=\tfrac{208}{375},
\]
and the second alone has frontier
\[
         \tfrac14(7/10)+\tfrac34(7/10)^2=\tfrac{217}{400}.
\]
Both are strictly smaller. In fact the mixed product is optimal. The line $y=(24/25)x+2/5$ passes through $(1/6,14/25)$. For products of length at least five the height is at most $(4/5)^5<2/5$. For lengths up to four it suffices to check the possible values of $C_{\kk}-(24/25)S_{\kk}$.

\[
\begin{array}{c|ccccc}
 |\kk| &0&1&2&3&4\\ \hline
 \max(C_{\kk}-(24/25)S_{\kk})&.04&.38&.4&.392&.3496
\end{array}
\]
The entries are exact finite decimals obtained by substituting $k_1=0,\ldots,|\kk|$ and $k_2=|\kk|-k_1$. This proves the upper bound on \eqref{eq:hull}. The converse of Theorem~\ref{thm:several} makes this numerical calculation a sharp statement about arbitrary conversions.
\end{example}

\section{Sparse blocks and their lifts}\label{sec:blocks}

\subsection{The outer space}

Take $\ell$ groups of $t$ blocks, each with $m$ positions. The underlying string consists of
\[
                   n=\ell t m
\]
bits called flags. A block is \emph{live} when exactly one of its flags equals one. A dead block has all flags zero. We use only strings of these two types of blocks. For a vector $\jj=(j_1,\ldots,j_\ell)\in\{0,\ldots,t\}^{\ell}$, the level $\jj$ consists of the strings with $j_i$ live blocks in group $i$. Write $\ttt=(t,\ldots,t)$. At level $\jj$ take the uniform distribution, obtained independently in each group by choosing a uniform $j_i$-subset of blocks and then choosing the position of the one independently and uniformly in each selected block.

Given two level vectors with $0\le h_i<a_i\le t$ for all $i$, define a partial Boolean function with yes levels $\aVec,\ttt$ and no level $\hh$. All other strings, including those with more than one mark in a block, are left outside the promise. We will take $a_i=\lceil c_i t\rceil$ and $h_i=\lfloor s_i t\rfloor$ in the proof of the main theorem.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.29cm,y=.40cm,font=\small]
\foreach \y/\name in {0/{0},2/{2},4/{4}}{
 \node[left] at (-.5,\y+.5) {$j=\name$};
 \foreach \p in {0,7,14,21}{
  \foreach \x in {0,...,5}
   \draw[ink!45] (\p+\x,\y) rectangle ++(1,1);
 }
}
\foreach \x in {1,11,14,24} \fill[pine] (\x,4) rectangle ++(1,1);
\foreach \x in {1,24} \fill[pine] (\x,2) rectangle ++(1,1);
\draw[clay,thick] (1,1.9) rectangle (2,5.1);
\draw[clay,thick] (24,1.9) rectangle (25,5.1);
\draw[ink,thick,dashed] (11,1.9) rectangle (12,5.1);
\node[above] at (1.5,5.1) {$+$};
\node[above] at (24.5,5.1) {$+$};
\node[above] at (11.5,5.1) {$-$};
\end{tikzpicture}
\caption{One group with four blocks of six positions. The marked conjunction requires two hits and forbids a third. It accepts the middle string. Deletion of a block can rescue a failing conjunction, which must be included in any estimate on the scale of one deletion.}
\label{fig:blocks}
\end{figure}

The full level provides a large supply of yes inputs. There are $m^{\ell t}$ strings there. After averaging on this level, a conjunction requiring one particular positive flag in each of $k$ distinct blocks has probability $m^{-k}$. This small but exactly known normalizing factor will let us compare all levels without counting the number of conjunctions in a representation.

\subsection{The communication problem}

For definiteness put
\begin{equation}\label{eq:length}
 L=L(n)=\big\lceil100\log(n+1)\big\rceil,\qquad N=nL.
\end{equation}
Alice and Bob each receive $N$ bits, grouped into $n$ strings of length $L$. For each flag take the inner product of the two corresponding strings over $\F_2$. Denote the resulting vector by $g^n(x,y)$, where
\[
             g(x_b,y_b)=\IP_L(x_b,y_b)
                =\sum_{r=1}^{L}x_{b,r}y_{b,r}\pmod 2.
\]
The composed problem evaluates the partial function just defined on this vector. Either value of a flag is achievable. For each flag string $z$ let $U_z$ be the uniform distribution over all pairs with $g^n(x,y)=z$. The distribution $U_z$ is a product of independent uniform choices within the individual fibers. We first choose the outer string and then draw a pair from $U_z$. We do not weight the string by the cardinality of its fiber. This distinction keeps the live positions uniform.

For a function $F$ on input pairs let $F_\jj$ denote its mean under this two-stage experiment for level $\jj$. For a function $H$ on flag strings use $H_\jj$ for its mean directly on the outer level. If $\ell=1$, we omit boldface.

\begin{lemma}[Block tests]\label{lem:blocktest}
For each group $i$, the lifted problem has a private protocol of parameters $(a_i/t,h_i/t)$ at cost
\[
            L+\lceil\log t\rceil+\lceil\log m\rceil.
\]
More generally for any $0\le k_i\le t$ there is a private test unambiguous on every allowed block string whose acceptance probability at every input of level $\jj$ is
\begin{equation}\label{eq:prodR}
             R_{\kk}(\jj)=\prod_{i=1}^{\ell}R_{t,k_i}(j_i).
\end{equation}
Its cost is at most $|\kk|$ times the preceding bound.
\end{lemma}

\begin{proof}
For the first protocol Alice samples a uniform block in group $i$. A label specifies the block, a position and Alice's $L$-bit string there. Alice checks the block against her coin and the string against her input. Bob checks the inner product at that position. Canonical fixed-length encodings reject any out-of-range index. The sampled block permits exactly one valid label when live and none otherwise.

For the second protocol Alice samples $k_i$ distinct blocks uniformly in group $i$, independently across groups. Use a tuple of labels in order of group and increasing block number within each group. Alice checks this order and agreement with the sampled sets. This prevents permutations of a successful tuple from creating extra proofs. All chosen blocks must be live. The product of the corresponding sampling probabilities is \eqref{eq:prodR}, with a factor zero when $k_i>j_i$. The empty choice has one unconditional proof.
\end{proof}

This protocol works for an arbitrary number of groups fixed in advance. Different protocols on the same function use different choices of group. No single run is required to meet all source parameters at once. Confusing these two quantifiers would replace the intersection of the classes in \eqref{eq:several} by the stronger requirement of a common protocol.

\subsection{Combinatorics of one conjunction}\label{sec:literals}

A literal is a test that a particular flag is one or a test that it is zero. A conjunction of width at most $d$ requires all of at most $d$ such tests. A conical $d$-junta is a nonnegative linear combination of such conjunctions. All sums may be taken finite. An equivalent definition uses nonnegative functions each depending on at most $d$ flags, by expanding such a function over its possible input patterns.

Consider a conjunction $Q$. Delete repeated literals. Opposite requirements at one flag, or two positive requirements in a single block, make $Q$ identically zero on the allowed strings. Drop such terms throughout. In every remaining conjunction let $k_i$ count positive requirements in group $i$. We call $\kk$ its vector of positive counts.

\begin{lemma}[Removing negative tests]\label{lem:negative}
If $Q$ has width at most $d<m$, put
\[
             M_\jj=m^{-|\kk|} R_{\kk}(\jj).
\]
Then simultaneously at every level
\begin{equation}\label{eq:negative}
       (1-d/m)M_\jj\le Q_\jj\le M_\jj .
\end{equation}
In particular $Q_\jj\le Q_\ttt/(1-d/m)$.
\end{lemma}

\begin{proof}
The probability of including the required blocks of group $i$ in a uniform live set is $\binom{j_i}{k_i}/\binom{t}{k_i}$. Conditional on these inclusions all required positions match with probability $m^{-|\kk|}$. This gives $M_\jj$ for the positive part. If it vanishes there is nothing to prove. Conditional on success of the positive part, any negative requirement within a required block holds automatically. In a different block the probability of hitting a particular forbidden position is at most $1/m$, since the block need not even be live. A union bound gives \eqref{eq:negative}. Finally $M_\jj\le M_\ttt$.
\end{proof}

If $H=\sum_Q b_Q Q$ with $b_Q\ge0$, write
\begin{equation}\label{eq:mass}
      \lambda_{\kk}=\sum_{Q\text{ with counts }\kk}
                              b_Q m^{-|\kk|},\qquad
               T_\jj=\sum_{\kk}\lambda_{\kk} R_{\kk}(\jj).
\end{equation}
Then $T_\ttt=\sum_{\kk}\lambda_{\kk}$ and
\begin{equation}\label{eq:massbound}
       (1-d/m)T_\jj\le H_\jj\le T_\jj
                  \le T_\ttt\le H_\ttt/(1-d/m).
\end{equation}
Crucially $T_\ttt$, a weighted sum after normalizing by the probabilities of the positive tests, can be bounded even if the original coefficient sum $\sum_Q b_Q$ is very large.

\section{From rectangles to acceptance probabilities}\label{sec:transfer}

We give a quantitative version of the transfer. It is useful both with fixed $t$ and when the fraction of missing blocks tends to zero. In the latter case one must choose a block length that makes the error estimates small on the scale of a single block. We will allow any $L$ at least as large as \eqref{eq:length} here, and specify the larger constant when needed.

\subsection{The imported theorem}

We use the following form of the junta theorem. Stating the errors separately will make the dependence on the protocol cost explicit.

\begin{theorem}[G\"o\"os--Lovett--Meka--Watson--Zuckerman \cite{GLMWZ}, Theorem~1]\label{thm:glm}
For the inner product gadget of length $L\ge100\log n$ and a rectangle $R$ in the input space of $g^n$, for every integer $d\ge1$ there exists a conical $d$-junta $H_R$ such that for every $z\in\{0,1\}^n$,
\[
 (1-\rho) H_R(z)-\tau
        \ \le\ U_z(R)\ \le\
            (1+\rho)H_R(z)+\tau .
\]
One can take $\rho=K_0\,2^{-\gamma L}$ and $\tau=K_0\,2^{-\gamma dL}$ for absolute positive constants $K_0,\gamma$, for sufficiently large $n$.
\end{theorem}

We use only widths $d\le n$. The displayed parameters weaken the exponential bounds there by choosing a common exponent constant and a common prefactor. No acceptance or error condition on $R$ is required. In particular the theorem is applicable to rectangles meeting the promise in very few points and to rectangles that accept only on no inputs.

\begin{lemma}[Coefficient accounting]\label{lem:weight}
If $F=\sum_R b_R\ind_R$ is a nonnegative combination of rectangles with total weight at most $W$, then there is a conical $d$-junta $H$ with
\[
           \abs{F_\jj-H_\jj}\le \rho H_\jj+W\tau
\]
at every level.
\end{lemma}

\begin{proof}
Take $H=\sum_R b_R H_R$. On each fiber the relative errors sum to at most $\rho H(z)$ and the additive errors to at most $W\tau$. Average over the level. Positivity of the coefficients is essential in both estimates.
\end{proof}

\subsection{Two rectangle combinations}

Let a cost-$C$ public protocol be given on the lifted domain. For this argument it need only be unambiguous at every input of the full level $\ttt$. It need not satisfy any accuracy conditions. Let
\[
 p=\Pr_r[K_r>0],\qquad
 P=\E_r K_r,\qquad
 D=\E_r\binom{K_r}{2}.
\]
We use the letter $D$ for the expected number of unordered pairs in this and subsequent sections. The domain of a partial function will be specified by its promise. We have
\begin{equation}\label{eq:two}
      p\le P\le p+D,\qquad P_\ttt=p_\ttt\le1,\qquad D_\ttt=0.
\end{equation}
Indeed, if $k\ge1$ then $k-1\le\binom k2$, and zero gives equality of all three counts. Equality $p=P$ holds wherever there is unambiguity.

Writing $R_{r,i}$ for a rectangle on seed $r$, with empty rectangles added up to $2^C$, gives
\begin{align}
 P &=\sum_r\Pr[r]\sum_i\ind_{R_{r,i}},\label{eq:P}\\
 D &=\sum_r\Pr[r]\sum_{i<j}\ind_{R_{r,i}\cap R_{r,j}}.\label{eq:D}
\end{align}
The second sum uses the \emph{same} coin outcome in both rectangles. Intersections of rectangles are rectangles. Thus the weights are at most $2^C$ and $\binom{2^C}{2}$, respectively. The possibly large cardinality of the seed space does not multiply the bounds, because its probabilities sum to one.

\begin{remark}
Two tempting shortcuts fail. Squaring $P$ counts pairs of witnesses drawn on independent seeds and need not vanish on a yes input. Also, $P$ itself need not be small when soundness error is small. For instance, on a fixed no input it is possible to cover that input with every label on a fraction $s$ of the seeds and with none on the remaining seeds. The contribution to $P$ would be $s2^C$. We require an argument transferring $D_\ttt=0$ to other levels.
\end{remark}

\subsection{Uniform control of collisions}

\begin{lemma}\label{lem:collisions}
Suppose $d/m=\delta\le1/2$ and
\[
              \eta=\max\{\rho,2^{2C}\tau\}\le1/4 .
\]
There is a conical $d$-junta $H$ such that at every level, promised or otherwise,
\begin{align}
               D_\jj&\le 5\eta,\label{eq:Dbound}\\
               H_\jj&\le 4,\qquad
                  |p_\jj-H_\jj|\le10\eta.\label{eq:accurate}
\end{align}
In addition $H_\ttt\le (1+\eta)/(1-\eta)$.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:weight} first on $D$ and denote the resulting junta by $J$. Since $D_\ttt=0$ and $J\ge0$,
\[
           J_\ttt\le\frac{\eta}{1-\eta},\qquad
           J_\jj\le \frac{\eta}{(1-\eta)(1-\delta)}
\]
by \eqref{eq:massbound}. The upper estimate in Lemma~\ref{lem:weight} now gives
\[
 D_\jj\le (1+\eta)\frac{\eta}{(1-\eta)(1-\delta)}+\eta
             \le \tfrac{13}{3}\eta\le5\eta .
\]
Apply the same lemma to $P$ using \eqref{eq:P}. The full-level bound in \eqref{eq:two} shows that the corresponding $H$ satisfies
\[
   H_\ttt\le\frac{1+\eta}{1-\eta},\quad
   H_\jj\le\frac{1+\eta}{(1-\eta)(1-\delta)}\le4 .
\]
Hence $|P_\jj-H_\jj|\le5\eta$. Combine this with
$0\le P_\jj-p_\jj\le D_\jj$.
\end{proof}

The error $5\eta$ in \eqref{eq:Dbound} has no additive term proportional to $\delta$. Normalizing a possible collision by a level at which collisions vanish has replaced a potentially large cost by the factor $(1-\delta)^{-1}$. This feature will be needed when $\delta$ is substantially larger than $1/t$.

\begin{proposition}[Approximation by sampling]\label{prop:sample}
Under the hypotheses of Lemma~\ref{lem:collisions} there are weights $\pi_{\kk}\ge0$, supported on $0\le k_i\le t$ with $|\kk|\le d$, of total at most one, such that
\begin{equation}\label{eq:sample}
          \max_{\jj}\left|p_\jj-\sum_{\kk}
                 \pi_{\kk}R_{\kk}(\jj)\right|
                       \le 16\eta+6\delta .
\end{equation}
\end{proposition}

\begin{proof}
Use \eqref{eq:mass} on $H$. Write $M=T_\ttt$. Its bound is
\[
             M\le\frac{1+\eta}{(1-\eta)(1-\delta)}
                       \le 1+6\eta+2\delta \le 4 .
\]
For the middle inequality use $(1+\eta)/(1-\eta)\le1+3\eta$ and $(1-\delta)^{-1}\le 1+2\delta\le2$. The two sides of \eqref{eq:massbound} differ by at most $4\delta$. Set $\pi_{\kk}=\lambda_{\kk}/\max\{1,M\}$. This costs at most $(M-1)_+\le6\eta+2\delta$ at any level. Adding the error in \eqref{eq:accurate} proves \eqref{eq:sample}.
\end{proof}

The representation in \eqref{eq:sample} is simultaneous. There is no extra factor for the number of levels. It is a representation of averages. A protocol whose behavior on individual inputs varies within each level need not have the pointwise behavior of a sampling protocol.

\subsection{Choice of the gadget length and width}\label{sec:width}

We will use the preceding results along arbitrary infinite subsequences of block sizes $m\to\infty$, with $\ell$ fixed and $2\le t\le m$. Suppose $C=o(mL)$. Choose a sufficiently large absolute $A_0$ and set
\begin{equation}\label{eq:width}
           d=\left\lceil A_0\frac{C+\log(n+1)}{L}\right\rceil .
\end{equation}
Then $d=o(m)$, it is at least one, and eventually it is less than $m/2$. If $\gamma A_0\ge4$,
\[
           2^{2C}\tau\le K_0\,2^{-2C}(n+1)^{-4}.
\]
At length \eqref{eq:length} the relative error tends to zero. This suffices for a fixed constant gap. To obtain $\eta=o(1/t)$ when $t$ grows, take instead
\begin{equation}\label{eq:long}
          L=\lceil B_0\log(n+1)\rceil,\qquad
               B_0\ge \max\{100,4/\gamma\}.
\end{equation}
Then $\rho\le K_0(n+1)^{-4}$. One may also choose $L=\lceil 100\log^2(n+1)\rceil$ without choosing a constant depending on the theorem. In the estimates below we use \eqref{eq:long} when invoking the smaller error in a growing number of blocks.

At fixed $t$ and $\ell$, these lengths with a fixed multiplier are logarithmic in $N$ and $mL=N/(\ell t)$. Thus ruling out a subsequence with $C=o(mL)$ gives a linear lower bound. Indeed, if the positive ratios of minimum costs to $mL$ had no eventual positive lower bound, one could choose increasing lengths on which they tend to zero. When $t$ grows the scale $mL$ need not be linear in $N$. We retain it explicitly in those applications.

\begin{remark}[A quantitative estimate]
With \eqref{eq:long} and \eqref{eq:width}, even if the cost ratio does not tend to zero we have
\[
 \delta\le A_0\frac{C}{mL}+\frac{1+A_0/B_0}{m}.
\]
For any fixed ratio small enough to give $\delta\le1/2$, Proposition~\ref{prop:sample} therefore approximates the averaged probabilities with error $O(C/(mL)+1/m)$. The constants come from the rectangle theorem and do not depend on the source or target errors.
\end{remark}

\section{Optimality at positive soundness error}\label{sec:comparison}

\subsection{Finite levels}

The geometry at finite $t$ is useful in its own right. Fix the promise levels $\aVec,\hh,\ttt$ of Section~\ref{sec:blocks}. For $w\ge0$ define $F_t(w)$ by the finite program
\begin{equation}\label{eq:finite}
 \begin{aligned}
    \text{maximize}\quad &\sum_{\kk}\lambda_{\kk}R_{\kk}(\aVec)\\
    \text{subject to}\quad&
        \sum_{\kk}\lambda_{\kk}R_{\kk}(\hh)\le w,\qquad
        \sum_{\kk}\lambda_{\kk}\le1,\qquad \lambda_{\kk}\ge0 .
 \end{aligned}
\end{equation}
All indices satisfy $0\le k_i\le t$. As elsewhere, $\ell$ is fixed. The lower bound required at $\aVec$ also holds at $\ttt$ for a mixture of the block tests, since $R_{\kk}(\ttt)=1$. We keep $\aVec,\hh$ implicit in $F_t$.

\begin{proposition}[Finite-level frontier]\label{prop:finite}
For $t,\aVec,\hh$ fixed, $0\le v<u\le1$, and $m\to\infty$, the minimum public and private costs on this lifted promise satisfy the following dichotomy.
\begin{enumerate}
\item If $u\le F_t(v)$, the private cost is $O_{\ell,t}(\log(N+1))$.
\item If $u>F_t(v)$, the public cost is $\Omega_{\ell,t,u,v}(N)$.
\end{enumerate}
\end{proposition}

\begin{proof}
A maximizing finite mixture is implemented by Lemma~\ref{lem:blocktest}. Alice selects the term and checks the proof tag. She can reject on leftover weight. The number of possible terms and the maximum number of queried blocks are bounded in terms of $\ell,t$.

For the second part suppose there are protocols along a subsequence of cost $o(mL)$. Proposition~\ref{prop:sample} gives a vector of weights for each $m$ with
\[
 \sum_{\kk}\pi_{\kk}R_{\kk}(\aVec)\ge u-o(1),
       \qquad
 \sum_{\kk}\pi_{\kk}R_{\kk}(\hh)\le v+o(1).
\]
The index set is fixed. Take a convergent subsequence in the compact simplex of subprobability vectors. The limiting weights are feasible in \eqref{eq:finite} and have value at least $u$. This contradicts the hypothesis.
\end{proof}

The same reduction applies when several levels are prescribed. It suffices for the full level to be a yes level. We state a form that also permits constraints on averages at levels having no correctness interpretation.

\begin{corollary}\label{cor:finitepoly}
Fix $\ell,t$. Among lists with no simultaneous proofs on the full level and cost $o(mL)$, the set of possible limiting vectors of average acceptances on \emph{all} levels is the convex hull
\[
         \operatorname{conv}\bigl(\{0\}\cup
                  \{(R_{\kk}(\jj))_{\jj}:0\le k_i\le t\}\bigr).
\]
Every point is attained at each $m$ by a private protocol of logarithmic cost unambiguous on every allowed block string.
\end{corollary}

\begin{proof}
The necessity follows from \eqref{eq:sample} and compactness. For sufficiency the mixture of block tests realizes the desired probabilities pointwise on each level. The bound on cost is for fixed $t,\ell$.
\end{proof}

\subsection{Moving the levels to the source parameters}

When $t$ increases, set $a_i=\lceil c_i t\rceil$ and $h_i=\lfloor s_i t\rfloor$. The rounding favors the source tests. In particular even for irrational parameters the protocols have exact source guarantees with uniform finite coins. There is no rounding of the target.

\begin{lemma}[Uniform power approximation]\label{lem:powers}
If $\max_i c_i<1$, then
\[
 \max_{0\le k_i\le t}\abs{R_{\kk}(\aVec)-C_{\kk}}\longrightarrow0,\qquad
 \max_{0\le k_i\le t}\abs{R_{\kk}(\hh)-S_{\kk}}\longrightarrow0
\]
as $t\to\infty$.
\end{lemma}

\begin{proof}
The elementary coupling used below is a special case of the comparison between sampling with and without replacement studied by Diaconis and Freedman \cite{DF}. For any fixed $k$, $R_{t,k}(j)$ is the probability of seeing only live blocks in a sample of size $k$ without replacement. Sampling with replacement gives $(j/t)^k$. Couple the two samples by using the with-replacement sample if all its labels are distinct, and making a fresh sample without replacement otherwise. The probability of the exceptional case is at most $\binom k2/t$. Hence
\[
         \abs{R_{t,k}(j)-(j/t)^k}\le \binom k2/t .
\]
Changing $j/t$ by at most $1/t$ changes the $k$th power by at most $k/t$. These bounds, with the telescoping product inequality for factors in $[0,1]$, control any fixed finite set of indices.

For the remaining indices choose $b$ strictly between $\max_i c_i$ and one. For all sufficiently large $t$ each $a_i/t$ and $h_i/t$ is at most $b$. A sample without replacement has success probability at most $(j/t)^k$, since each successive conditional success probability is at most $j/t$. The inequality also holds if $k>j$. Thus all four products in the assertion are at most $b^{|\kk|}$. Taking the finite set $|\kk|\le K$ and then $K$ large proves the claim.
\end{proof}

\begin{proposition}\label{prop:positivenec}
Suppose $v>0$ and $u>H_\A(v)$. For every sufficiently large fixed $t$ the rounded block promise has private cost $O_{\A,t}(\log(N+1))$ at every source and public cost $\Omega_{\A,t,u,v}(N)$ at the target.
\end{proposition}

\begin{proof}
Necessarily $\max_i c_i<1$, since otherwise $H_\A(v)=1$. Take $A,B$ from Lemma~\ref{lem:hull}. By Lemma~\ref{lem:powers} for any $\xi>0$ and every sufficiently large $t$ we have
\begin{equation}\label{eq:supportfinite}
        R_{\kk}(\aVec)\le A R_{\kk}(\hh)+B+\xi
                          \qquad(0\le k_i\le t).
\end{equation}
Indeed the two approximation errors in the lemma can be taken smaller than $\xi/(A+1)$. Summing with feasible weights in \eqref{eq:finite} gives
\[
              F_t(v)\le Av+B+\xi=H_\A(v)+\xi .
\]
The nonnegative intercept allows a total mass smaller than one. Choose $\xi<u-H_\A(v)$ and apply Proposition~\ref{prop:finite}. Lemma~\ref{lem:blocktest} gives the source protocols.
\end{proof}

This proof fixes $t$ before proving a lower bound in $m$. One gains linear cost precisely because the number of groups and the chosen number of blocks are constant. The proof does not claim a common positive constant for the linear lower bound over targets arbitrarily close to the frontier.

\section{Zero soundness and the diagonal}\label{sec:exact}

At $v=0$ an exact constraint can distinguish limits from attainable points. Repeating a test of perfect completeness and positive soundness error can give arbitrarily small positive error. An intersection of classes may also contain a test of imperfect completeness and zero error on no inputs. We need an example respecting both types of sources.

\subsection{Equality at zero error}

Write $\mathrm{EQ}_b$ for equality of two $b$-bit strings. It has a private protocol of perfect completeness and any fixed positive soundness error $\sigma$ at cost $O_\sigma(\log(b+1))$. This familiar example is useful in studying the UAM coin models \cite{GPW,KN}. We recall a construction to make the size and the proof labels explicit.

Choose $q=2^r>b/\sigma$ with $r=O_\sigma(\log(b+1))$ and regard the strings as coefficient vectors of polynomials over $\F_q$ of degree at most $b-1$. Alice draws a uniform $\alpha$ in this field. The label is the ordered pair of $\alpha$ and her polynomial value at $\alpha$. Alice checks both fields of the label. Bob checks agreement with his evaluation at the displayed argument. There is only one possible label passing Alice's test. On unequal inputs the difference polynomial is nonzero and has at most $b-1$ roots, giving the desired probability. The cost is $2r$. This is the univariate polynomial identity test, a special case of the method in \cite{Schwartz}.

\begin{lemma}[Exact soundness for equality]\label{lem:eq}
If a public protocol for $\mathrm{EQ}_b$ has completeness at least $u>0$ and zero soundness error, its cost is at least $b+\log u$.
\end{lemma}

\begin{proof}
For every seed in the support, every accepting rectangle avoids every off-diagonal input. A rectangle with two different diagonal points contains an off-diagonal point, so each rectangle covers at most one diagonal entry. A list of cost $C$ covers at most $2^C$ diagonal points. On the other hand, its expected number of covered diagonal points is at least $u2^b$. Compare the two bounds.
\end{proof}

The expectation is needed even for this simple example. For $u<1$ it is possible to cover a different subset of the diagonal on each seed.

\subsection{A promise sharing two tests}

For a partial function $G$ on $b$-bit strings define $G\diamond\mathrm{EQ}_b$ on pairs of $2b$-bit strings $(x,z),(y,w)$ by
\begin{align*}
  G(x,y)=1,\ z=w        &\quad\Longrightarrow\quad 1,\\
  G(x,y)=0,\ z\ne w     &\quad\Longrightarrow\quad 0.
\end{align*}
All other inputs are outside its promise. Either coordinate alone gives a valid test with its own parameters. The next lemma quantifies how much of the requirement on the first coordinate remains at exact target soundness.

\begin{lemma}[Averaging over the diagonal]\label{lem:diagonal}
A public protocol of cost $C$ for $G\diamond\mathrm{EQ}_b$ with parameters $(u,0)$ gives a public protocol of cost at most $C$ for $G$ with completeness at least $u$ and soundness error at most $2^{C-b}$.
\end{lemma}

\begin{proof}
Draw an independent public string $Z$ uniformly on $\{0,1\}^b$ and apply the protocol at $(x,Z),(y,Z)$. This restriction preserves the rectangle property. If $G(x,y)=1$, each possible $Z$ gives a promised yes input, so completeness and unambiguity hold.

For $G(x,y)=0$ the evaluated point is deliberately outside the promise. Fix the original seed in its support and consider each accepting rectangle on the slice obtained by fixing $x,y$. In the remaining variables $z,w$ it is a rectangle avoiding every off-diagonal pair, by exact soundness on the product promise. Thus it contains at most one pair $(Z,Z)$. There are at most $2^C$ labels, giving conditional acceptance at most $2^{C-b}$. Averaging over the original seed proves the assertion.
\end{proof}

\begin{proposition}\label{prop:zeronec}
If $u>H_\A(0)=c_*$, there is a family of private cost $O_\A(\log(N+1))$ at every source and public cost $\Omega_{\A,u}(N)$ at $(u,0)$.
\end{proposition}

\begin{proof}
If $c_*=0$, every $s_i>0$. Equality with soundness error $\min_i s_i$ suffices by Lemma~\ref{lem:eq}. Suppose $0<c_*<1$. Fix a large integer $t$ and use the one-group block promise $G$ with
\[
             h=0,\qquad a=\lceil c_*t\rceil,\qquad a/t<u .
\]
The exact finite objective at a soundness budget $w\in[0,1]$ is
\begin{equation}\label{eq:finitezero}
                    F_t(w)= a/t+(1-a/t)w .
\end{equation}
Indeed the empty test costs one in the constraint of \eqref{eq:finite}. Every nonempty test costs zero there and has value at most $a/t$ at level $a$. Weight $w$ on the empty test and $1-w$ on the single test attains the bound.

Let $b=tmL$ be the length per party in $G$ and use $G\diamond\mathrm{EQ}_b$. Each source with $s_i=0$ uses $G$, achieving completeness $a/t\ge c_*\ge c_i$. The other sources use the equality coordinate. The costs are $O_\A(\log(2b+1))$ by Lemma~\ref{lem:blocktest} and the equality construction. If no source has $s_i>0$, the equality coordinate can still be included.

Choose a fixed $w>0$ so small that \eqref{eq:finitezero} is less than $u$. A sequence of public target protocols along a subsequence with $C=o(b)$ would give protocols on $G$ with completeness $u$ and error $2^{C-b}\le w$ eventually, by Lemma~\ref{lem:diagonal}. This contradicts Proposition~\ref{prop:finite}. Thus the public cost is $\Omega(b)$. As $m$ varies, successive lengths have bounded ratio. Padding by unused bits preserves the upper bound and a restriction fixing the padding to zero preserves the lower bound up to a constant factor. The case $c_*=1$ has no failed target.
\end{proof}

The dependence of $t$ on $u$ in this proof will be eliminated in the next section. The key point is that the diagonal argument works with an arbitrarily small fixed tolerated soundness error on $G$.

\section{One family for all failed targets}\label{sec:family}

The examples so far can be chosen after specifying the target. There is also a single choice for each fixed list of source parameters. This is useful for separating the effect of changing the two parameters from the effect of changing the underlying problem.

\subsection{Uniform cost bounds}

For fixed $\A$, include the following problems in a countable list. Within every item $m$ is a free positive integer and the gadget length is \eqref{eq:length}.
\begin{enumerate}
\item For each $t\ge2$ take the $\ell$-group promise with the rounded levels from Section~\ref{sec:comparison}.
\item When $0<c_*<1$, also take for every $t\ge2$ the one-group promise with $h=0$, $a=\lceil c_*t\rceil$, combined with equality as above. This includes harmless cases $a=t$.
\item When $c_*=0$ include ordinary equality at every length.
\end{enumerate}
Enumerate the items as $E_1,E_2,\ldots$, with the free length parameter suppressed. Every item has a private protocol for each source parameter at cost at most
\[
                         K_\A\log(b+1)
\]
where $b$ is its length per party and $K_\A$ is independent of the item index. Indeed $m,t,\ell$ in the block tests are all at most $b$ when present, the gadget length is $O(\log(b+1))$ with absolute constant, and all positive soundness errors used for equality come from a fixed finite list. Equality at length $b$ itself can be treated as an item with free parameter $b$.

For each item the attainable lengths increase to infinity with successive ratios bounded by an absolute constant. For the block items this follows from $m+1\le2m$ and
\[
   \lceil100\log(2n+1)\rceil
          \le \lceil100\log(n+1)\rceil+100\le 2L(n).
\]
Doubling the lengths within a diagonal item preserves this ratio. We do not need the estimates for the lifted lower bound at small $m$.

\subsection{The selector}

At length $N$ reserve $b_N=\lceil\log(N+1)\rceil$ bits of each party for an index $i\in\{1,\ldots,N\}$. Write $M=N-b_N$. An index is available if item $E_i$ has an attainable length at most $M$. For each available index use the largest such length. Promise that both indices are the same available index, that the next bits are a promised input of that item at its chosen length, and that the remaining bits are zero. Output the item's answer. If no index is available the promise can be empty.

A proof names the index and supplies a proof of the selected source test. Each party verifies the tag against its own input. They may prepare independent coins for all available tests and use just the selected coordinates. This requires a finite private space at every length and does not impose a cost for drawing coins. For a uniform finite implementation take product spaces with their uniform distributions. Only one index can be valid, so unambiguity survives. The cost is at most
\[
                b_N+\lceil K_\A\log(N+1)\rceil .
\]
For a particular source, all tests achieve the same required pair or better. Thus selecting among them according to the input is legitimate.

Fix now a failed target. If $v>0$, Proposition~\ref{prop:positivenec} supplies a fixed item $E_i$ that is hard at the target. If $v=0$, the proof of Proposition~\ref{prop:zeronec} supplies one. At every sufficiently large $N$ the same index $i$ is available and its length is at least a constant times $N$, by the bounded ratio of successive lengths and $M/N\to1$. A public protocol on the selector family restricts to a public protocol on this item, by fixing both indices and unused bits. The target cost is therefore $\Omega(N)$, with the constant allowed to depend on the target.

\begin{proof}[Completion of Theorems~\ref{thm:several} and \ref{thm:one}]
The selector is a single family with every asserted separation, since private protocols give public protocols of the same cost. Proposition~\ref{prop:easy} treats all feasible targets. The specialization $\ell=1$ and the chord calculation in Section~\ref{sec:geometry} give Theorem~\ref{thm:one}.
\end{proof}

There is no countability restriction on the set of targets. The countable list indexes finite block counts, and each fixed failed target admits an integer block count. For irrational source parameters the rounding prescription defines a family as a mathematical object. No computable representation of arbitrary reals is part of our model. With rational parameters the selector and all source protocols can be specified with integer arithmetic, finite field operations and uniform finite choices.

\section{Limits of acceptance profiles}\label{sec:profiles}

A small collection of levels sufficed for Theorem~\ref{thm:one}. The same proof constrains an entire acceptance profile. We describe the limiting objects for one group and then indicate the extension to several groups.

\subsection{A representation theorem}

Suppose $t=t(m)\to\infty$ with $t\le m$ and $L$ as in \eqref{eq:length}. Let $p_{m,j}$ denote the averaged acceptance probability at level $j$ for a protocol of cost $o(mL)$ unambiguous on the full level. Define
\[
           f_m(x)=p_{m,\lfloor tx\rfloor},\qquad 0\le x\le1.
\]
No unambiguity or accuracy assumption at the other levels is needed.

\begin{theorem}[Profile limits]\label{thm:profiles}
Every such sequence has a subsequence converging uniformly on each $[0,b]$ with $b<1$, and pointwise at $1$. The possible limits are exactly the functions
\begin{equation}\label{eq:profile}
 f(x)=
 \begin{cases}
   \displaystyle\sum_{k=0}^{\infty}w_k x^k,&0\le x<1,\\[4pt]
   W,&x=1,
 \end{cases}
 \qquad w_k\ge0,\qquad \sum_{k=0}^{\infty}w_k\le W\le1.
\end{equation}
Every such limit is achievable by private protocols of cost $O(\log^2(N+1))$ unambiguous at every level. If $f$ is continuous at $1$, convergence to $f$ along the selected subsequence is uniform on $[0,1]$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:sample} the sequence has the same limit behavior as a sequence
\[
             g_m(x)=\sum_{k=0}^t\pi_{m,k}
                                R_{t,k}(\lfloor tx\rfloor)
\]
of mixtures of total mass $W_m\le1$. Extend the weights by zero for $k>t$. Pass to a subsequence on which $W_m\to W$ and, for every fixed integer $k$, $\pi_{m,k}\to w_k$. This follows by successively taking convergent subsequences in $[0,1]$ for each coordinate and then taking the diagonal. For each $K$ the sum of the first $K+1$ limit weights is at most $W$, proving the mass bound.

Uniformly for $x\in[0,b]$, the terms with $k>K$ have total contribution at most $b^{K+1}$. The same is true for the series in \eqref{eq:profile}. For each remaining fixed index the coupling in Lemma~\ref{lem:powers} gives
\[
   \sup_{0\le x\le1}|R_{t,k}(\lfloor tx\rfloor)-x^k|
        \le \frac{k(k+1)}{2t}.
\]
First fix $K$ and let $m$ tend to infinity, then let $K$ grow. At $x=1$ the mixture value is $W_m$. If $f$ is continuous at $1$, monotone convergence gives $\sum_k w_k=W$. In this case the total mass of terms with $k>K$ is uniformly small for all sufficiently large $m$ when $K$ is large. This proves uniform convergence on the closed interval by the same finite truncation.

For sufficiency put $K_m=\min\{t,\lceil\log(m+1)\rceil\}$. For indices $0\le k<K_m$ use weights $w_k$ and put weight $W-\sum_{k<K_m}w_k$ on $K_m$. Reject on leftover probability. This has the required pointwise coefficient limits, total mass and tail bound. Use Lemma~\ref{lem:blocktest} with Alice checking the sampled index and the ordered set of blocks. The additional index costs at most $\lceil\log(K_m+1)\rceil$ bits. At most $K_m$ blocks are tested, so the cost is $O(\log^2(N+1))=o(mL)$. Rounding each weight down on a sufficiently fine rational mesh of step $o(1/K_m)$ gives the same limits with uniform finite coins.
\end{proof}

The term $W-\sum w_k$ can be viewed as mass at an infinite exponent. It records tests that succeed on the full level but are nearly useless at any fixed density below one. For example, choosing $\lceil\log(m+1)\rceil$ blocks whenever $t$ permits does this. The possible jump at one explains why pointwise statements for fixed densities cannot alone capture the first-order behavior near perfect completeness.

\subsection{Profiles on the faces of a cube}

For several groups one must distinguish escape in different coordinates. For example, sampling more and more blocks just in group 1 gives a limiting response that vanishes whenever $x_1<1$, regardless of the other densities. To cover this possibility put
\[
      \overline{\N}_0=\N_0\cup\{\infty\},\qquad
      x^\infty=\ind_{\{x=1\}}\quad(0\le x\le1).
\]
We will use products of these functions, retaining the convention $0^0=1$.

\begin{proposition}\label{prop:multilimit}
For fixed $\ell$ use the assumptions of Theorem~\ref{thm:profiles}, with $n=\ell tm$ and the point of evaluation $\jj$ given by $j_i=\lfloor t x_i\rfloor$. The subsequential limit profiles are exactly
\[
        f(\xx)=\sum_{\kk\in\overline{\N}_0^\ell}
                 w_{\kk}\prod_{i=1}^{\ell} x_i^{k_i},
            \qquad w_{\kk}\ge0,\qquad
                      \sum_{\kk}w_{\kk}\le1 .
\]
One can choose a subsequence giving uniform convergence on every product in which each factor is either $\{1\}$ or a closed interval $[0,b_i]$ with $b_i<1$.
\end{proposition}

\begin{proof}
Again replace the protocol by the mixtures in Proposition~\ref{prop:sample}. For each positive integer $K$, record for each index $k_i$ its exact value if less than $K$ and a star otherwise. Sum the weights in each cell of this finite partition of the exponent vectors. Along one subsequence all cell weights for every $K$ converge, including the total weight. The limiting finite tables are consistent under coarsening because the corresponding finite sums were consistent before taking limits.

For clarity, one can obtain the limiting weights without choosing coordinates in any particular order. Lay out adjacent half-open intervals in $[0,W)$ of lengths the limiting cell weights at $K=1$, where $W$ is the limit of the total weight. Subdivide each interval into the intervals of its child cells at $K=2$, and continue. Each point follows a nested sequence of cell labels. In a coordinate, either an integer appears and stays fixed, or a star persists forever. Record the latter as $\infty$. The sets of points recorded with each vector are measurable as countable intersections of intervals. There are countably many vectors. Their measures give weights $w_{\kk}$ of total $W$ and realize every finite table.

On a product of the specified kind, the factors with $x_i=1$ give exactly one at all levels of approximation. For a fixed $K$, a star at a coordinate with $x_i\le b_i<1$ makes the product at most $b_i^K$, both for the sampling probabilities and for the limiting formula. On all other cells the factors different from one have bounded indices, so the uniform estimate in the preceding proof applies. Summing the errors using the bound on the total mass, then taking $K$ large, gives the claimed convergence.

Conversely replace each exponent, including $\infty$, by its minimum with $K_m$ from Theorem~\ref{thm:profiles}. The resulting finite table agrees with every fixed earlier partition once $K_m$ exceeds the partition threshold. Its mixture can be implemented with at most $\ell K_m$ tested blocks and $O_\ell(\log(K_m+1))$ bits for the index. The preceding convergence argument applies.
\end{proof}

\subsection{Restrictions on attainable profiles}

As a consequence, a sequence of desired limiting probabilities prescribed for many densities can face stronger restrictions than monotonicity. For one group the series in \eqref{eq:profile} has all derivatives nonnegative in $(0,1)$. Indeed on every compact subinterval the differentiated series of each fixed order is absolutely and uniformly convergent, by comparison with the corresponding derivative of the geometric series. In particular $f$ is convex there. The finite situation also has a direct expression for the signs.

\begin{proposition}\label{prop:diff}
For fixed $t$, let $v_0,\ldots,v_t$ be proposed limiting acceptance probabilities in the setting of Corollary~\ref{cor:finitepoly} for one group. They are attainable if and only if $v_t\le1$ and
\[
           \Delta^k v_0\ge0\qquad(0\le k\le t),
\]
where $\Delta v_j=v_{j+1}-v_j$ and $\Delta^0$ is the identity. The weights are unique and equal to $\binom tk\Delta^k v_0$.
\end{proposition}

\begin{proof}
Pascal's identity gives $\Delta \binom jk=\binom j{k-1}$ for $k>0$, and the constant basis function has zero difference. Thus evaluation of the $k$th difference at zero recovers the coefficient of $\binom jk$ in a linear combination of these functions. The basis is complete because the evaluation matrix at $j=0,\ldots,t$ is triangular with diagonal entries one. Multiplying the coefficients by $\binom tk$ expresses $v$ in the normalized basis of \eqref{eq:preview}. Their sum is $v_t$. Apply Corollary~\ref{cor:finitepoly}.
\end{proof}

For example, the four probabilities $(0,0,1/2,1)$ are increasing and convex on $j=0,1,2,3$. But $\Delta^3v_0=1-3/2<0$, so they cannot occur in the low-cost limit. This demonstrates a use of the whole profile beyond a single completeness-versus-soundness inequality.

\section{Near equality on the frontier}\label{sec:stability}

The two adjacent powers in the upper bound are also forced in the limit in an averaged sense. To make the assertion precise suppose $0<s<c<1$, $0<v<1$, and
\[
        s^{j+1}<v<s^j,\qquad
        \theta=\frac{v-s^{j+1}}{s^j-s^{j+1}}.
\]
Use one group with $t=t(m)\to\infty$, $t\le m$, $a=\lceil ct\rceil$, $h=\lfloor st\rfloor$, and $L$ as in \eqref{eq:length}. Let protocols of cost $o(mL)$ be unambiguous on the full level, with averaged acceptances
\begin{equation}\label{eq:almost}
            p_h\le v+o(1),\qquad
            p_a\ge B_{c,s}(v)-o(1).
\end{equation}
The next conclusion concerns all levels, including those on which there was no lower or upper target.

\begin{theorem}[Stability of the averaged profile]\label{thm:stable}
Under \eqref{eq:almost},
\[
  \max_{0\le i\le t}\left|p_i-
       \theta(i/t)^j-(1-\theta)(i/t)^{j+1}\right|\longrightarrow0 .
\]
Any approximating weights as in \eqref{eq:sample} with uniform error tending to zero satisfy
\[
    \pi_j\to\theta,\qquad \pi_{j+1}\to1-\theta,\qquad
                     \sum_{k\ne j,j+1}\pi_k\to0 .
\]
For $v=s^j$ with $j\ge1$ the same assertion holds with the single power $j$ and weight one.
\end{theorem}

\begin{proof}
Choose $A,B$ as in \eqref{eq:line}. They are strictly positive. Define the slack of exponent $k$ by
\[
                    d_k=A s^k+B-c^k .
\]
It is zero at $j,j+1$ and strictly positive elsewhere. Since $d_k\to B$, the infimum $d_*$ outside these two indices is positive.

Write $M=\sum_k\pi_k$, $S=\sum_k\pi_k s^k$ and $Y=\sum_k\pi_k c^k$. The approximation in Lemma~\ref{lem:powers} and \eqref{eq:almost} give $S\le v+e$ and $Y\ge Av+B-e$ with $e=o(1)$ nonnegative. The exact identity
\[
         Av+B-Y=A(v-S)+B(1-M)+\sum_k\pi_k d_k
\]
implies
\begin{align}
        B(1-M)+d_*\sum_{k\ne j,j+1}\pi_k&\le (1+A)e,
                 \label{eq:stableslack}\\
                       v-e/A\le S&\le v+e.\label{eq:stableS}
\end{align}
It follows that the two remaining weights have sum tending to one and that their weighted sum with coefficients $s^j,s^{j+1}$ tends to $v$. The unique solution of the limiting system is $(\theta,1-\theta)$. The uniform approximation of each fixed basis function in Theorem~\ref{thm:profiles} now gives the assertion on all levels.

At $v=s^j$ take the arithmetic mean of the two supporting lines on either side of this point. Both have positive slope and intercept, and a product has zero slack for the mean only if it has zero slack for both. This leaves just exponent $j$. The same argument proves concentration on that index.
\end{proof}

By \eqref{eq:stableslack}, the weight outside the exposed indices is bounded linearly in the combined slack $e$ for fixed parameters. This is a property of the averaged positive representations. An actual rectangle protocol need not draw a repetition number or implement the sampling procedure internally. Nothing in the proof infers a decomposition of an individual rectangle into disjoint block tests.

\section{A sharper estimate for deletions}\label{sec:deletion}

The approximation in Proposition~\ref{prop:sample} has an additive term of order $d/m$. A completeness loss of order $1/t$ may be much smaller. To resolve such a loss we compare two levels directly, keeping the negative literals until the last step.

In this section use one group, $m$ positions per block and $t$ blocks. The integer $t$ need not be at most $m$. Take $n=mt$ and
\[
                 L\ge B_0\log(n+1)
\]
with $B_0$ from \eqref{eq:long}. The estimates of Section~\ref{sec:width} still hold for arbitrary $t\ge2$ as $m\to\infty$. Indeed $\log(n+1)/L\le1/B_0$ gives $d=o(m)$ under $C=o(mL)$, and $\eta=O((n+1)^{-4})=o(1/t)$. Neither implication uses an upper bound on $t$.

\subsection{Coupling two live sets}

Fix a consistent width-$d$ conjunction $Q$ with $k$ distinct positive blocks. Let $q$ be the number of blocks to be erased, $1\le q\le t$. First choose a full string uniformly at random, and then erase a uniform $q$-subset of the blocks, independently of all positions. Erasing a block means changing all its flags to zero. The final string is uniform on level $t-q$. Put $\alpha=q/t$ and $\delta=d/m<1$.

\begin{lemma}[Deletion estimate]\label{lem:delete}
For all such $Q$ one has
\begin{equation}\label{eq:delete}
  0\le Q_{t-q}-Q_t R_{t,k}(t-q)
                    \le \alpha \frac{\delta}{1-\delta} Q_t .
\end{equation}
\end{lemma}

\begin{proof}
A full string satisfying $Q$ still satisfies it after deletion exactly when no required block is erased. The probability, including initial success, is $Q_t R_{t,k}(t-q)$. This proves the lower estimate and identifies what remains for the upper estimate.

A full string failing $Q$ can be rescued only if all positive requirements were already present and some negative requirement failed. These full strings have probability at most $m^{-k}\delta$ by the union bound conditional on the positive requirements. For any such string choose the first offending negative literal in a fixed order. Its block must be erased for a rescue. The probability that this particular block is erased, conditional on the entire original string, is $q/t$. Thus the total probability of rescue is at most $\alpha m^{-k}\delta$. Since $Q_t\ge m^{-k}(1-\delta)$ by Lemma~\ref{lem:negative}, the claim follows.
\end{proof}

The term $\alpha$ in front of the width error is essential. A comparison that separately estimates the cost of the negative requirements at both levels need not give this factor.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,box/.style={draw=ink,rounded corners=2pt,align=center,inner sep=4pt},arr/.style={-{Latex},draw=ink}]
\node[box] (root) at (0,0) {full string};
\node[box] (ok) at (-3,-1.45) {all tests pass};
\node[box] (fail) at (2.6,-1.45) {at least one test fails};
\node[box,draw=pine] (stay) at (-3.75,-3.35) {keep all\\required blocks};
\node[box,draw=clay] (neg) at (0,-3.35) {only negative\\tests fail};
\node[box] (pos) at (3.75,-3.35) {a positive\\test fails};
\draw[arr] (root)--(ok);
\draw[arr] (root)--(fail);
\draw[arr] (ok)--(stay);
\draw[arr] (fail)--(neg);
\draw[arr] (fail)--(pos);
\node[align=center,below=2mm of stay] {probability\\$R_{t,k}(t-q)$};
\node[align=center,below=2mm of neg] {rescue probability\\at most $q/t$};
\node[align=center,below=2mm of pos] {no rescue\\possible};
\end{tikzpicture}
\caption{Contributions to success after deletion. The probabilities in the bottom row condition on the original string in the indicated case. An initial success that loses a required block makes no contribution.}
\label{fig:deletion}
\end{figure}

\subsection{Weighting by full-level acceptance}

Use the junta $H$ from Lemma~\ref{lem:collisions}. Write $H=\sum_Q b_Q Q$ and put
\begin{equation}\label{eq:weightsfull}
            w_k=\sum_{Q\text{ with }k\text{ positive blocks}} b_Q Q_t,
                  \qquad W=\sum_k w_k=H_t .
\end{equation}
These weights include the effects of the negative literals at the full level. They differ from the weights in \eqref{eq:mass}, which used just the probabilities of the positive literals.

\begin{proposition}\label{prop:full}
For a protocol unambiguous on the full level, under the hypotheses of Lemma~\ref{lem:collisions},
\begin{align}
   W&\le1+10\eta,\label{eq:W}\\
   \sum_k w_k R_{t,k}(h)&\le p_h+10\eta
                    &&(0\le h\le t),\label{eq:h}\\
   p_{t-q}&\le\sum_k w_k R_{t,k}(t-q)
                 +\alpha\frac{\delta}{1-\delta}W+10\eta .
                                                    \label{eq:tq}
\end{align}
\end{proposition}

\begin{proof}
Use $H_t\le p_t+10\eta$ for \eqref{eq:W}. Sum the lower estimate in Lemma~\ref{lem:delete} with $t-h$ deletions for \eqref{eq:h}, with equality for the junta when $h=t$. Sum the upper estimate with $q$ deletions for \eqref{eq:tq}. The remaining errors are from \eqref{eq:accurate}.
\end{proof}

\begin{corollary}[Empty no level]\label{cor:empty}
If $p_0\le v$, then
\[
      p_{t-q}\le 1-(1-v)\alpha
          +\alpha\frac{\delta}{1-\delta}(1+10\eta)+20\eta .
\]
Under $C=o(mL)$ this reads $p_{t-q}\le 1-(1-v)\alpha+o(\alpha)$ uniformly for $1\le q\le t$. The leading bound is attained by mixing the unconditional proof with probability $v$ and a single block test with probability $1-v$.
\end{corollary}

\begin{proof}
The coefficient of $w_0$ in \eqref{eq:h} at $h=0$ is one and all other coefficients vanish, so $w_0\le v+10\eta$. Each $k\ge1$ has $R_{t,k}(t-q)\le1-\alpha$. Hence the main sum in \eqref{eq:tq} is at most $(1-\alpha)W+\alpha w_0$. Substitute \eqref{eq:W}. Finally $\eta=o(1/t)$ and $\delta=o(1)$, proving the uniform form.
\end{proof}

\section{The leading loss near completeness one}\label{sec:slope}

\subsection{The coefficient from repetition}

Fix $0\le s<1$, $0\le v<1$. For $s>0$ and $v>0$ let $j,\theta$ be as in \eqref{eq:theta}, and define
\[
       D_s(v)=\theta j+(1-\theta)(j+1).
\]
For $s=0$ set $D_0(v)=1-v$, including at $v=0$. For $s>0$ and $v=0$ no finite repetition count gives zero soundness, and we exclude that case from the finite-coefficient statements. When the coefficient is finite,
\begin{equation}\label{eq:slope}
            B_{1-\alpha,s}(v)
                = 1-D_s(v)\alpha+O_{s,v}(\alpha^2)
             \qquad(\alpha\downarrow0).
\end{equation}
In the nonzero case this is just the binomial expansion of the two fixed powers. For $s=0$ the formula is exact without a remainder.

Although \eqref{eq:slope} concerns a constant-parameter comparison evaluated at different values of $\alpha$, the coefficient will remain sharp for a single family in which $\alpha$ depends on input length. That conclusion does not follow by substitution into the earlier lower bound. There the number of blocks was chosen after fixing a gap.

\begin{lemma}[Integer slopes]\label{lem:integer}
When $0<s<1$ and $0<v<1$ there are constants $A,B>0$ with
\begin{equation}\label{eq:degree}
        k\ge A-Bs^k\quad(k\in\N_0),\qquad
                          D_s(v)=A-Bv.
\end{equation}
\end{lemma}

\begin{proof}
The curve $y=\log x/\log s$ is strictly convex and decreasing on $(0,1]$. Its values at $s^k$ are $k$. The line through successive points $(s^j,j),(s^{j+1},j+1)$ has $B=1/(s^j-s^{j+1})$, $A=j+Bs^j$. All other powers lie outside their interval and hence on or above the extended line by convexity. Interpolation gives the identity.
\end{proof}

\subsection{A block promise with nonzero soundness}

Let $1\le q<t$ and write $\alpha=q/t$. Take the one-group promise with yes levels $t-q,t$ and no level $h=\lfloor st\rfloor$, assuming $h<t-q$. Let $m,t\to\infty$ and suppose $\alpha\to0$. We keep $L$ as in Section~\ref{sec:deletion}.

\begin{theorem}[Optimal first-order coefficient]\label{thm:first}
For each fixed $s,v$ in the finite-coefficient regime, every sequence of public protocols of cost $o(mL)$ unambiguous on the full level and satisfying $p_h\le v$ obeys
\begin{equation}\label{eq:loss}
         p_{t-q}\le 1-D_s(v)\alpha+o(\alpha).
\end{equation}
There are private UAM protocols on these promises of cost $O_{s,v}(L+\log(mt))$ attaining completeness at least $1-D_s(v)\alpha$ and soundness error at most $v$.
\end{theorem}

\begin{proof}
For $s=0$ use Corollary~\ref{cor:empty}. Otherwise define
\[
              d_t(k)=\frac{1-R_{t,k}(t-q)}{\alpha},
                          \qquad 0\le k\le t.
\]
For each fixed $k$, $d_t(k)\to k$. To see this, view a sample as $k$ ordered distinct choices. Each hits the deleted set with probability $\alpha$, and every pair hits it with probability $q(q-1)/(t(t-1))\le\alpha^2$. The union bound and the first pair correction give
\[
                    k-\binom{k}{2}\alpha\le d_t(k)\le k .
\]
The function $d_t(k)$ is nondecreasing, since a larger sample can keep all earlier positions and append new ones.

Take $A,B$ from Lemma~\ref{lem:integer}. We claim that uniformly for $0\le k\le t$,
\begin{equation}\label{eq:uniformslope}
               d_t(k)\ge A-BR_{t,k}(h)-e_t,\qquad e_t\to0 .
\end{equation}
Choose an integer $K>A+1$. For $k\ge K$ the left side exceeds $A$ eventually, using monotonicity and $d_t(K)\to K$. For each of the finitely many smaller indices use $R_{t,k}(h)\to s^k$ and \eqref{eq:degree}. The largest positive deficit on this finite set tends to zero.

Use \eqref{eq:weightsfull} and sum \eqref{eq:uniformslope}. We obtain
\[
 \begin{aligned}
 \sum_k w_k R_{t,k}(t-q)
     &=W-\alpha\sum_k w_k d_t(k)\\
     &\le (1-\alpha A+\alpha e_t)W
                 +\alpha B\sum_k w_k R_{t,k}(h)\\
     &\le (1-\alpha A+\alpha e_t)(1+10\eta)
                 +\alpha B(v+10\eta).
 \end{aligned}
\]
In the last step the coefficient of $W$ is positive for large $t$. Applying \eqref{eq:tq}, using $\delta=o(1)$ and $\eta=o(\alpha)$, proves \eqref{eq:loss}. No bound on the mean value of $k$ for the approximating weights was needed.

For attainability mix the block tests of sizes $j,j+1$ with probabilities $\theta,1-\theta$. The no level gives $R_{t,k}(h)\le (h/t)^k\le s^k$. The yes levels give at least $1-k\alpha$ by the union bound and full acceptance at $t$. This proves all the assertions, including unambiguity by Lemma~\ref{lem:blocktest}.
\end{proof}

\subsection{Length-dependent source parameters}

For $N\to\infty$ let $\epsilon_N>0$ satisfy
\begin{equation}\label{eq:schedule}
            \epsilon_N\to0,\qquad
                  \frac{N\epsilon_N}{\log(N+1)}\longrightarrow\infty .
\end{equation}
Outside finitely many lengths the source $(1-\epsilon_N,s)$ is admissible. We consider sequences of protocols required to meet the pairs at all sufficiently large lengths.

\begin{theorem}[A shrinking completeness deficit]\label{thm:schedule}
For fixed $s,v$ in the finite-coefficient regime, the following two statements hold.
\begin{enumerate}
\item Any source protocol of cost $C_N$ with parameters $(1-\epsilon_N,s)$ gives, within its coin model, a protocol of cost $O_{s,v}(C_N+1)$ with soundness error at most $v$ and completeness at least $1-D_s(v)\epsilon_N$.
\item There is one family with private source cost $O_s(\log(N+1))$ for which each fixed improvement of the coefficient costs $\Omega(N\epsilon_N)$ publicly. More precisely, for each fixed $0<\xi\le D_s(v)$, requiring completeness at least
\[
                 1-(D_s(v)-\xi)\epsilon_N
\]
and soundness error at most $v$ has public cost $\Omega_{s,v,\xi}(N\epsilon_N)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For the first assertion take the optimal mixture for $v$ as in Section~\ref{sec:geometry}. The union bound on failures in each product gives the asserted completeness. This argument uses no rate assumption on $\epsilon_N$ besides admissibility.

For the lower bound set
\begin{equation}\label{eq:choice}
  t=\lceil1/\epsilon_N\rceil,\quad
  L=\lceil B_0\log(N+1)\rceil,\quad
  m=\left\lfloor\frac{N}{tL}\right\rfloor .
\end{equation}
Then $t\to\infty$, $1/t\le\epsilon_N$ and $(1/t)/\epsilon_N\to1$. By \eqref{eq:schedule}, $m\to\infty$, $mL\sim N\epsilon_N$, and the input length $tmL$ is at most $N$. Since $L\ge B_0\log(mt+1)$, the estimates of Section~\ref{sec:deletion} apply with these actual gadget lengths. Pad the strings by fixed zeros to length $N$.

Use the one-group promise with yes levels $t-1,t$ and no level $\lfloor st\rfloor$. A private one-block test has completeness at least $1-\epsilon_N$ and soundness error at most $s$. The test costs $O(\log(N+1))$. A subsequence of public protocols at the improved target with cost $o(N\epsilon_N)$ would have cost $o(mL)$ after fixing padding. Theorem~\ref{thm:first} would give
\[
  1-(D_s(v)-\xi)\epsilon_N\le
                1-D_s(v)/t+o(1/t)
                        =1-D_s(v)\epsilon_N+o(\epsilon_N).
\]
This contradicts fixed $\xi>0$.
\end{proof}

In the special case $s=0$ the lower bound for improved completeness has a matching upper bound on the same family. This upper bound uses an exact protocol and does not rely on the asymptotic coefficient.

\begin{corollary}\label{cor:sharpzero}
Fix $s=0$, $v<1$, and $0<\xi\le1-v$. In the family of Theorem~\ref{thm:schedule}, the minimum public and private costs for the improved target are $\Theta(N\epsilon_N)$.
\end{corollary}

\begin{proof}
On the two yes levels at least one of the first two blocks must be live. At the no level both are dead. Alice can send her strings for the first two blocks in $2mL$ bits, allowing Bob to decide exactly. Naming this deterministic transcript supplies a private UAM protocol as in Section~\ref{sec:model}. The lower bound is Theorem~\ref{thm:schedule}.
\end{proof}

For example, take $\epsilon_N=N^{-\beta}$ for fixed $0<\beta<1$. At zero source soundness this gives, for any fixed target soundness error $v<1$, a logarithmic source and cost $\Theta(N^{1-\beta})$ for perfect completeness. More generally this is the cost of improving the optimal leading coefficient by any positive constant up to $1-v$. The example works for $\beta$ arbitrarily close to one because there is no requirement $t\le m$ in the deletion proof.

\begin{remark}
The rate assumption \eqref{eq:schedule} ensures that the number $m$ of positions per block tends to infinity. At $\epsilon_N$ of order $\log(N+1)/N$ the construction need not give growing $m$. We make no extrapolation of the lower bound to smaller deficits. Also, for a positive fixed $s$ and target $v=0$, equality already gives a linear lower bound for any target completeness bounded below by a positive constant, irrespective of the rate of the source deficit.
\end{remark}

\section{Application to approximate counting}\label{sec:wapp}

We describe an additional feature of the example with an empty no level. A procedure in the ordinary randomized communication model witnesses membership in a number of approximate counting classes. It is useful to track its probability scale because a UAM proof label and a randomized choice of a single flag play different roles.

\subsection{Two conventions}

We use the one-sided definitions in \cite[Definitions~23 and 26]{GLMWZ}. For related terminology distinguishing the one-sided and two-sided conventions see Watson \cite[Section~3]{Watson}. An ordinary randomized communication protocol with acceptance probability $p$ has scale $z>0$ and error $\varepsilon$ for a partial function if
\begin{align}
    (1-\varepsilon)z\le p(x,y)\le z
                        &\qquad\text{on yes inputs},\\
       0\le p(x,y)\le\varepsilon z
                        &\qquad\text{on no inputs}.
\end{align}
For $\WAPP^{\rm cc}_{\varepsilon}$ the cost counts public-coin communication plus $\log(1/z)$. For $\UWAPP^{\rm cc}_{\varepsilon}$ it counts private-coin communication only. Here the initial letter U in $\UWAPP$ refers to allowing the scale to be arbitrarily small without a cost charge. No unambiguity rule is imposed on this ordinary randomized protocol.

The distinction between a scale shared by all promised inputs and an absolute success probability is important. For example, thinning an acceptance event by an input-independent factor preserves the ratio of its probabilities across inputs while multiplying the scale by that factor. It does not preserve a UAM completeness parameter.

\begin{theorem}\label{thm:wapp}
There is one family of partial functions with all the following properties.
\begin{enumerate}
\item It belongs to $\WAPP^{\rm cc}_\varepsilon$ and $\UWAPP^{\rm cc}_\varepsilon$ at logarithmic cost for every fixed $0<\varepsilon<1/2$.
\item It belongs to $\U^\priv_{1-\varepsilon,\varepsilon}$ at logarithmic cost for every such $\varepsilon$.
\item Its public and private UAM costs at perfect completeness and any fixed soundness error $v<1$ are both $\Theta(\sqrt N)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Take $s=0$ and $\epsilon_N=1/\sqrt N$ in Theorem~\ref{thm:schedule}. The latter two conclusions follow from that theorem and Corollary~\ref{cor:sharpzero}, choosing $\xi=1-v$ in the latter.

For the first, Alice samples a uniform block and a uniform position in it. She sends their indices and her $L$-bit string for this flag to Bob, who checks the inner product and accepts exactly when it is one. If both parties need the output, one more bit suffices. At level $j$ the probability is $j/(tm)$. Thus the three values on the promise are
\[
       0,\qquad (1-1/t)/m,\qquad 1/m .
\]
This works with $z=1/m$ and $\varepsilon=1/t$ using private coins. A public protocol can use the same experiment with the sampled indices public. The extra cost $\log m$ for the scale in the public model is at most $\log N$. For any fixed positive $\varepsilon$ all sufficiently large lengths have $1/t\le\varepsilon$. Finitely many early lengths can be decided exactly and included by increasing the constant in the cost.
\end{proof}

The same proof with an arbitrary schedule satisfying \eqref{eq:schedule} gives an $\epsilon_N$-error test in both scale conventions. The separation from perfect UAM within polylogarithmic classes follows whenever $N\epsilon_N$ grows faster than every polylogarithm. It uses an explicit protocol in each scale convention, without any comparison theorem between them.

\subsection{What changes in ordinary Arthur--Merlin communication}

The protocols for the examples also illustrate why the lower bounds concern a restriction of Arthur--Merlin communication. In the example of Theorem~\ref{thm:wapp}, one can ignore Alice's random block and simply ask the prover for \emph{some} live block. A proof gives the block, the position and Alice's string there. This has perfect completeness and zero soundness error at logarithmic cost. At level $t$ every one of the $t$ blocks gives a different accepting proof. There is no contradiction with the UAM lower bound.

More generally, if source and target parameters have a constant gap on both sides and the target allows positive soundness error and imperfect completeness, ordinary AM can use threshold repetition. On independent seeds collect a proof for each of a prescribed number of successes, which need not be unique. The existence event is a binomial tail, and a threshold strictly between $s$ and $c$ makes each error exponentially small by Hoeffding's inequality \cite{Hoeffding}. This procedure is unaffected by the possibility that many different subsets of successes work. The collision estimate in Section~\ref{sec:transfer} no longer starts from $D_\ttt=0$ for such a procedure.

\section{A query analogue}\label{sec:query}

One can study the amplification question without the inner product encoding. We give the query result for two reasons. It shows that the positive-count obstruction is present even before lifting. It also separates that obstruction from the precision needed in the rectangle theorem.

\subsection{Definition and statement}

Use the UAM decision tree convention of \cite[Section~8]{GPW}. On an $n$-bit input string, a random seed $r$ and a guess $g$ determine a deterministic decision tree $T_{r,g}$ of height at most $D$. The guess set is finite but there is no bound on its cardinality in terms of $D$. Acceptance means there exists a guess for which $T_{r,g}$ accepts. For each yes input and each seed in the support, at most one guess may accept. Write $\U^\dt_{c,s}$ for the resulting classes at polylogarithmic query cost.

\begin{theorem}\label{thm:query}
For partial functions on bit strings and any finite nonempty list $\A$ as in Section~\ref{sec:geometry},
\[
      \bigcap_i \U^\dt_{c_i,s_i}\subseteq\U^\dt_{u,v}
                         \quad\Longleftrightarrow\quad
                   u\le H_\A(v).
\]
Each failed inclusion has a witness with source cost one query and target cost $\Omega(n)$. A single family for all failed targets has source cost $O(\log(n+1))$ and linear target cost at each fixed failed pair.
\end{theorem}

The positive direction of Theorem~\ref{thm:query} follows by checking each guessed tuple consecutively, rejecting if any check fails. The random choice of product is part of the seed and only guesses in the indicated branch are allowed. Thus the query cost of the product is at most the sum of the individual query costs.

\subsection{Conjunctions without a coefficient budget}

A deterministic tree of height $D$ has one conjunction for each accepting leaf, formed from the outcomes along the path. Repeated tests can be removed, and paths with conflicting outcomes can be dropped. For a fixed guess the accepting paths are mutually disjoint. Therefore the number $K_r$ of accepting guesses on a fixed seed equals a sum of width-$D$ conjunctions. The number $\binom{K_r}{2}$ equals a sum of width-$2D$ conjunctions by intersecting accepting paths of distinct guesses. Taking expectations over seeds gives conical juntas $P,D'$ of widths $D,2D$, where $D'$ denotes the expected pair count.

There need not be a useful bound on the total coefficient weight. However, there is no error in this representation. If $2D<m$ and unambiguity holds on the full level, Lemma~\ref{lem:negative} applied to the pair count yields
\[
                  0\le D'_\jj\le\frac{D'_\ttt}{1-2D/m}=0 .
\]
Each level distribution has full support within the level. Nonnegativity then implies that every seed in the support is unambiguous on every allowed block string, even outside the original promise. This is a stronger conclusion than we needed for communication.

Here is also a direct view of this last implication. If two distinct guesses had accepting paths on some block string, the joint path would use fewer than $m$ tests. In every dead block there would be a position it had not tested. Adding a mark at such a position in each dead block would retain both accepting paths and give a full-level string, a contradiction.

Consequently $P_\jj=p_\jj$ throughout. When $D=o(m)$, \eqref{eq:massbound} gives the analogue of Proposition~\ref{prop:sample} with error $O(D/m)$, with no hypothesis on the number of guesses. Explicitly, $\sum\lambda_\kk\le(1-D/m)^{-1}$ and $P_\jj$ differs from the corresponding sum of sampling probabilities by at most $(D/m)/(1-D/m)$. Reducing total mass to one if needed costs at most the same amount.

\subsection{The lower bound at positive error}

Take directly the outer promise on $\ell tm$ bits. The one-query source test in group $i$ chooses a block uniformly and guesses the unique marked position, querying that flag. On the rounded levels its parameters are at least as good as the source pair. Guesses are unambiguous on all allowed block strings.

If $u>H_\A(v)$ and $v>0$, choose $t$ fixed as in Proposition~\ref{prop:positivenec}. Then $F_t(v)<u$. A subsequence of query algorithms of height $o(m)$ would have mixtures approximating their averages with error tending to zero by the preceding argument. Passing to a convergent subsequence of the finite simplex would give $F_t(v)\ge u$, as in Proposition~\ref{prop:finite}. This proves the linear lower bound since $\ell,t$ are fixed.

\subsection{Zero target error}

For $0<\sigma<1$ let $J_{\sigma,b}$ denote the partial function with yes string $1^b$ and no strings of Hamming weight at most $\lfloor\sigma b\rfloor$. Sampling one uniform coordinate gives perfect completeness and soundness error at most $\sigma$. A protocol with exact soundness and positive completeness must use more than $\lfloor\sigma b\rfloor$ queries. Indeed an accepting path on $1^b$ of smaller or equal length could be reproduced by a string with ones exactly at the positions read on the path. This string would be a no input accepted on a seed of positive probability.

If $c_*=0$, use $\sigma=\min_i s_i$ and apply this example. If $0<c_*<u$, use the unlifted block promise $G$ of Proposition~\ref{prop:zeronec} with $b=tm$ bits. When some $s_i>0$ put $\sigma=\min_{i:s_i>0}s_i$. On the combined input $(x,z)$ take yes instances with $G(x)=1$ and $z=1^b$, and no instances with $G(x)=0$ and $|z|\le\lfloor\sigma b\rfloor$. The sources of positive error use the last $b$ bits, the others use $G$. If there is no source of positive error, just use $G$.

A subsequence of exact-soundness target algorithms of height $o(b)$ could be restricted to $z=1^b$. On $G(x)=1$ the resulting test has the required unambiguity and completeness. On $G(x)=0$ any accepting path could be reproduced with at most $\lfloor\sigma b\rfloor$ ones in the second coordinate, contradicting exact soundness. Thus the restriction gives an exact-soundness test for $G$ itself. This contradicts the finite-mixture argument with $F_t(0)=a/t<u$. It applies directly when only $G$ is used.

These examples extend to every length by padding. The selector of Section~\ref{sec:family} can be used for one family, reading the index deterministically in $O(\log(n+1))$ queries and then using the source tree for the indicated item. The shared seed may contain all required seed coordinates, and the guess can be required to be tagged by the selected index. Fixing the tag bits and padding retains the linear lower bound. This completes the proof of Theorem~\ref{thm:query}.

\subsection{A query cost at vanishing deficit}

The exact conical representation also gives a version of the rate result without a logarithmic block length. Suppose $\epsilon_n\to0$ and $n\epsilon_n\to\infty$. Use $t=\lceil 1/\epsilon_n\rceil$ and $m=\lfloor n/t\rfloor$ on an $n$-bit input with any remaining bits fixed to zero. On the one-group promise with $h=0$ and $a=t-1$, one query achieves parameters $(1-\epsilon_n,0)$. For each fixed $v<1$, perfect completeness at soundness error $v$ costs $\Theta(n\epsilon_n)$ queries.

Indeed, along any subsequence with query cost $o(m)$, we can use $H=P$ exactly above. Then Corollary~\ref{cor:empty} applies with $\eta=0$, $\delta=o(1)$ and $\alpha=1/t$. It rules out perfect completeness even if only the full level is required to have unique guesses. Conversely one can inspect the first two blocks completely with $2m$ queries. This proves the claim because $m\sim n\epsilon_n$. The same argument with \eqref{eq:loss} gives the lower bound for every fixed improvement of the coefficient $D_s(v)$ in the finite-coefficient regime. The query representation avoids all dependence on a gadget and all union bounds over guessed proofs.

\section{Coin models and exact boundaries}\label{sec:coins}

The common formula for public and private inclusion orders need not itself identify the two classes at the same pair of errors. Here we record the change-of-model consequences of the proof. These also explain where the ability to choose a probability exactly was used.

\subsection{Sampling a public list}

\begin{lemma}[Sparsification]\label{lem:newman}
Given a public protocol of cost $C$ and $0<\gamma<1$, there is a private one of cost
\[
                   C+O(\log(N+1)+\log(1/\gamma))
\]
whose acceptance probability differs by at most $\gamma$ on every input. On inputs of exact acceptance probability zero or one this value is preserved. The same pointwise unambiguity constraints are satisfied.
\end{lemma}

\begin{proof}
This is the sampling argument of Newman \cite{Newman} in the form needed in \cite[Remark~1]{GPW}. Sample $M$ independent public lists from the given law. At any input the empirical acceptance probability is the mean of $M$ Bernoulli variables. Hoeffding's inequality \cite{Hoeffding} bounds the probability of an absolute error larger than $\gamma$ by $2\exp(-2M\gamma^2)$. The union bound over at most $2^{2N}$ input pairs gives an acceptable fixed sample for
\[
                  M=\left\lceil (N+2)/\gamma^2\right\rceil .
\]
Indeed $2^{2N+1}\exp(-2N-4)<1$. Every sampled list can be taken in the support. Hence every input accepted with probability zero or one continues to have exactly that probability, and each list is unambiguous where required.

Alice privately chooses a uniform index from $[M]$. Include the index in the proof. Alice checks it against her coin, and both parties check membership in the indicated rectangle from the selected list. The list of possible labels has at most $M2^C$ members. The overhead is at most $\lceil\log M\rceil$ bits.
\end{proof}

\begin{corollary}\label{cor:cross}
For fixed parameters,
\[
     \bigcap_i\U^\priv_{c_i,s_i}\subseteq\U^\pub_{u,v}
                  \quad\Longleftrightarrow\quad u\le H_\A(v).
\]
The inclusion from all public sources to the private target holds whenever $u<H_\A(v)$, and fails whenever $u>H_\A(v)$. It also holds at equality if $H_\A(v)=1$.
\end{corollary}

\begin{proof}
The first assertion is immediate from Theorem~\ref{thm:several} and the direction from private to public. A failed target already separates private sources from public targets, which implies failure in the other direction as well.

For strict slack with $v>0$, choose a positive $w<v$ with $H_\A(w)>u$. Such $w$ exists by continuity of finite concave functions at interior points, or directly if the frontier is identically one on the positive interval. Build the public conversion for budget $w$, then apply Lemma~\ref{lem:newman} with error smaller than both gaps. For $v=0$ and $u<c_*$, take an available public protocol with zero soundness error and completeness $c_*$. The zero value is preserved exactly by the lemma and there is slack on the other side.

If $H_\A(v)=1$ and $v>0$, some $c_i=1$ by Lemma~\ref{lem:hull} and its proof. Repeating that protocol gives soundness error below $v/2$ with perfect completeness. Sparsify while preserving the latter exactly. At $v=0$ and $H_\A(0)=1$ there is a perfect test on both sides, for which a single positive-probability seed suffices.
\end{proof}

In particular, the symmetric-error class defined by allowing \emph{some} fixed $\epsilon<1/2$ is the same for the two coin models. The perfect-completeness class with fixed positive soundness error below one also agrees between them. The cross-model inclusion at an arbitrary exact, imperfect boundary point is not asserted here. In this sense keeping the two statements of Theorem~\ref{thm:one} separate is necessary for the proof.

\subsection{Finite fair bits}

If the only allowed randomness consists of finitely many independent fair bits, acceptance probabilities on fixed inputs are dyadic. All lower bounds above still hold against such protocols. To turn a separation into one in this narrower model, however, we must also put the source in it.

\begin{proposition}\label{prop:dyadic}
For every finite list $\A$ the simultaneous separating family of Theorem~\ref{thm:several} can be chosen with private source protocols using only finitely many independent fair bits. For conversions within either fair-bit model, all strict inequalities $u<H_\A(v)$ are attainable at cost $O_{\A,u,v}(1+\max_i C_i)$, as are frontier points attained by dyadic mixtures.
\end{proposition}

\begin{proof}
In the selector take the block counts $t$ to be powers of two. All required large-$t$ choices remain possible because the limiting inequalities hold for all sufficiently large $t$. The source protocols draw a uniform block, which is dyadic. They guess rather than draw the position. For equality take a field of order a power of two as in Section~\ref{sec:exact}. All source choices are now dyadic.

For the upper direction take the optimal two-point mixture supplied by Lemma~\ref{lem:hull}. If its two soundness coordinates differ, approximate the mixing weight by a dyadic one from the side favoring the smaller soundness coordinate. This cannot exceed the budget and the required loss in completeness can be made arbitrarily small. For equal soundness coordinates take the higher completeness point. Rejection and a single product need no extra random bits, and an exactly dyadic mixture has an exact implementation.
\end{proof}

The proposition does not assume that arbitrary rational coins can be generated exactly from a fixed number of fair bits. For example, the mixture probability $1/3$ in Figure~\ref{fig:curve} is not dyadic. Finite uniform spaces of unrestricted cardinality implement it directly. A protocol specific to a problem might realize the same guarantee in some other way.

\subsection{Scope}

The distinction between a global promise and a restriction on the distribution of test inputs deserves emphasis. Proposition~\ref{prop:minimax} uses \emph{all} distributions on the promised domain. Work of Andoni, Jiang and Weinstein \cite{AJW} uses distributional UAM for data structure questions involving product distributions. Our comparisons between uniform fibers at different levels do not impose independence between the two players' inputs. They do not give the same separation with a product-distribution requirement.

The witnesses here leave many pairs undefined. In particular, a block with two marks is excluded, and the diagonal construction relies on freedom at mixed inputs. Extending the functions by arbitrary values can invalidate the easy protocols. The theorems settle the stated conversion problem on partial functions, leaving the corresponding total-function problem separate. Nor do they impose a general lower bound on ordinary AM. The accepting multiplicities of that model can be large on the full level, eliminating the hypothesis behind Lemma~\ref{lem:collisions}.

\end{document}